\documentclass[11pt,a4paper,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.04in,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\usepackage{fancyhdr}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\numberwithin{equation}{section}

\hypersetup{pdftitle={Linear tower height in the induced removal lemma},pdfauthor={Anonymous}}
\newcommand{\twr}{\operatorname{twr}}
\title{\bfseries Linear tower height in the induced removal lemma}
\author{
Xiaolin Wang\thanks{School of Mathematics and Statistics, Fuzhou University, Fuzhou, China. Email: xiaolinw92@163.com.}
}
\date{}
\begin{document}
\maketitle

\begin{abstract}
For a graph $H$ on $h\ge 2$ vertices, let $\delta_H(\epsilon)$
be the largest $\delta$ such that every $n$-vertex graph
requiring at least $\epsilon n^2$ edge additions or deletions
to become induced $H$-free contains at least $\delta n^h$
induced copies of $H$.
We determine the optimal order of the tower height in the
induced graph removal lemma.
We prove that
\[
    \log^*(1/\delta_H(\epsilon))=O_H(1/\epsilon)
\]
for every fixed graph $H$, improving the previous bound of
$O_H(1/\epsilon^2)$ due to Sapir and Shapira.
Moreover, for every fixed $r\ge 3$, we prove that
\[
    \log^*(1/\delta_H(\epsilon))=\Theta_H(1/\epsilon)
\]
for every sufficiently large connected $K_r$-free graph $H$.
This answers a question of Conlon and Fox in the negative,
even for paths, cycles and stars of sufficiently large order.
We also prove that the tower height is $O_H(\log(1/\epsilon))$
when $H$ is obtained from a complete graph on at least five
vertices by deleting two disjoint edges.
\end{abstract}

\section{Introduction}

In 1973, Brown, Erd\H{o}s and S\'os~\cite{BES} asked whether
every $3$-uniform hypergraph on $n$ vertices in which no six
vertices span three edges has $o(n^2)$ edges.
In their celebrated resolution of this problem, Ruzsa and
Szemer\'edi~\cite{RS} developed an argument that yields
what is now known as the \emph{triangle removal lemma},
which states that every $n$-vertex graph containing $o(n^3)$
triangles can be made triangle-free by deleting $o(n^2)$
edges.

The \emph{graph removal lemma} extends this result to arbitrary
graphs. Following earlier work of Erd\H{o}s, Frankl and
R\"odl~\cite{EFR}, it was first stated explicitly by Alon,
Duke, Lefmann, R\"odl and Yuster~\cite{ADLRY} and by
F\"uredi~\cite{Furedi} (see~\cite[Section~1]{survey}).
It states that for every graph $H$ on $h$ vertices and every
$\epsilon>0$, there exists $\delta>0$ such that every $n$-vertex
graph containing fewer than $\delta n^h$ copies of $H$ can
be made $H$-free by deleting fewer than $\epsilon n^2$ edges.

A central problem in the study of graph removal lemmas is
to determine the quantitative dependence of $\delta$ on
$\epsilon$. The standard proof via Szemer\'edi's regularity
lemma~\cite{Sz} gives an upper bound on $1/\delta$ of tower type
with height polynomial in $1/\epsilon$.
Fox~\cite[Theorem~1]{Fox} gave a new proof of the
graph removal lemma, avoiding the regularity lemma and
reducing the tower height to $O_H(\log(1/\epsilon))$.

In this paper, we consider the induced version of the graph
removal lemma. In this setting, deleting an edge may create
new induced copies of $H$, and one allows both edge additions
and deletions. Alon, Fischer, Krivelevich and Szegedy~\cite{AFKS}
proved the \emph{induced graph removal lemma}, which states
that for every graph $H$ on $h$ vertices and every $\epsilon>0$,
there exists $\delta>0$ such that every $n$-vertex graph
containing fewer than $\delta n^h$ induced copies of $H$
can be made induced $H$-free by adding or deleting fewer
than $\epsilon n^2$ edges.

We consider finite simple graphs and take $h=|V(H)|\ge 2$.
To state the quantitative results precisely, let $N_H(G)$
denote the number of $h$-vertex subsets of $V(G)$ inducing
a copy of $H$, and let $D_H(G)$ denote the minimum number
of edge additions and deletions required to make $G$
induced $H$-free. Define
\[
    \delta_H(\epsilon)=\inf\left\{
    \frac{N_H(G)}{n^h}:
    |V(G)|=n\ge 1,\ D_H(G)\ge\epsilon n^2
    \right\}.
\]
Let $\twr(k)$ denote the tower of twos of height $k$, defined
recursively by $\twr(1)=2$ and $\twr(k+1)=2^{\twr(k)}$.
Write $\log^* x$ for the least number of iterations of the
binary logarithm needed to obtain a value at most one.
We abbreviate $\twr(k)$ to $T(k)$ and put
$L_H(\epsilon)=\log^*(1/\delta_H(\epsilon))$. All bounds concern
sufficiently small $\epsilon>0$, so the infimum is over a nonempty
set. Complementing both graphs preserves the parameters.
For cliques, induced and ordinary removal coincide since adding
edges cannot help destroy copies.

The original proof of the induced removal lemma~\cite{AFKS}
relies on a strong version of the regularity lemma and
gives a bound of wowzer type on $1/\delta_H(\epsilon)$.
Conlon and Fox~\cite[Theorem~1.3]{CF} obtained the first
tower-type bound, showing that
\[
    \log^*(1/\delta_H(\epsilon))\le (1/\epsilon)^{O_H(1)}.
\]
Sapir and Shapira~\cite[Corollaries~2 and~3]{SS} subsequently
improved this bound to $O_H(1/\epsilon^2)$ in general and to
$O_H(\log(1/\epsilon))$ for host graphs of edge density
$O(\epsilon)$.

Conlon and Fox (see~\cite[Introduction]{SS}
and~\cite[Problem~3.5]{Shapira}) asked whether Fox's bound for
the ordinary graph removal lemma extends to the induced
setting, that is, whether
\[
    \log^*(1/\delta_H(\epsilon))=O_H(\log(1/\epsilon))
\]
for every fixed graph $H$.

We answer this question in the negative and determine the
optimal order of the tower height for a large class of graphs.
\begin{theorem}\label{thm}
For every integer $r\ge 3$, there exists $n_0=n_0(r)$
such that every connected $K_r$-free graph $H$ on at least
$n_0$ vertices satisfies
\[
    \log^*(1/\delta_H(\epsilon))=\Theta_H(1/\epsilon)
\]
as $\epsilon\to 0$.
\end{theorem}

In particular, the optimal tower height is linear in $1/\epsilon$
even when $H$ is a sufficiently long path or cycle. The theorem
also applies to sufficiently large stars, complete bipartite
graphs and connected graphs of bounded maximum degree. More
generally, if each edge lies in at most $q$ triangles, one can
take $r=q+3$. No connectivity condition on the complement is needed.

\begin{theorem}\label{thm:upper}
For every fixed $H$ of order at least two, $L_H(\epsilon)=O_H(1/\epsilon)$.
\end{theorem}

Connectedness alone cannot force linear height even at arbitrarily
large order. Besides the ordinary clique case \cite{Fox}, we have the
following result. The join $A\vee B$ adds every edge between disjoint
graphs $A$ and $B$.
\begin{theorem}\label{thm:missing}
For each fixed $s\ge1$ and $H=K_s\vee C_4$, equivalently $K_{s+4}$
with two disjoint edges removed,
$L_H(\epsilon)=O_s(\log(1/\epsilon))$.
\end{theorem}

\paragraph{Proof overview.}
For the upper bound on the tower height, we use a variant
of the regularity argument of Conlon and Fox~\cite{CF}.
The key observation is that, with a suitable choice of
index function, the expected cost of cleaning a partition
can be controlled by the decrease of the index.
This allows us to terminate the refinement process after
$O(1/\epsilon)$ steps.

The lower bound is the main part of the proof.
We construct graphs that are $\Omega_H(1/t)$-far from being
induced $H$-free but have induced $H$-density at most
$1/\twr(\Omega(t))$. The construction is based on a system
of implications that recursively tests equality of binary
strings whose length grows as a tower in $t$.
The main difficulty is to implement these tests using a
bounded number of vertex classes while ensuring that the
system remains robust under edge modifications.

We prove Theorem~\ref{thm:upper} in Section~\ref{ent:section} and
construct the systems of implications in Section~\ref{rule:section}.
In Section~\ref{sec:projection} we reduce the lower bound to
controlling maps on a graph obtained by identifying vertices
of $H$ with equal closed neighbourhoods. Sections~\ref{pkt:section}
and~\ref{sec:finish} do this and complete the proof of Theorem~\ref{thm}.
Section~\ref{mis:section} proves Theorem~\ref{thm:missing}.

The abstract, introduction and recursive comparison construction
adapt the earlier public version of this paper~\cite{Wang}. We give
all arguments needed from that version in full.
In subsequent preprints, O'Dowd~\cite{OD} reported adapting the
recursive comparison method introduced here to obtain a matching
tower-height lower bound for ordinary removal of the Wagner graph,
and Xie and Zhu~\cite{XZ} reported extending the method to all graphs
of chromatic number at least four.

\section{A linear bound on the tower height}\label{ent:section}

We prove Theorem~\ref{thm:upper} with a dependence on the density of the
host graph. We use the cylinder decomposition of Duke, Lefmann and
R\"odl as presented in~\cite[Lemma~5.1]{CF}. Binary entropy pays for making pairs
complete or empty. In particular, when a pair of density \(z\) has a
subpair of density at most \(z/2\), the relevant divergence is at least
\(z/8\). This gives a bound linear in the cost of deleting the pair.

Write
\[
  \mathcal H(z)=-z\ln z-(1-z)\ln(1-z),\qquad 0\le z\le1,
\]
with \(0\ln 0=0\).

\begin{proposition}\label{ent:density}
Let \(H\) have \(v\ge2\) vertices and no isolated vertices. Suppose
\(G\) has \(n\) vertices, \(p=2e(G)/n^2\), and
\(D_H(G)\ge\epsilon n^2\), where \(0<\epsilon<1/2\). Then
\[
  \log_2^*\!\left(\frac{n^v}{N_H(G)}\right)
   =O_v\!\left(1+\log_2^*(1/\epsilon)
                    +\frac{\mathcal H(p)}{\epsilon}\right).
\]
\end{proposition}

\begin{proof}
Put
\[
 \rho=\epsilon/100,\qquad a_0=\binom v2,\qquad
 R_0=\binom{2v-2}{v-1},\qquad
 c_0=\frac{1}{4\binom{R_0}v},\qquad
 \sigma=\frac{c_0^v\rho^{a_0}}{100v^2}.
\]
We first assume that \(n\) is sufficiently large. The last step gives
the requisite bound on its size. Start with an equitable partition into
\(k_0=\lceil100/\epsilon\rceil\) nonempty parts. We will only refine
parts. For a partition \(\mathcal P=(V_1,\ldots,V_k)\), put
\(w_i=|V_i|/n\) and let \(p_{ij}\) be the edge probability for two
independent uniform vertices in \(V_i,V_j\), with a coincidence counted
as a nonedge. Define
\[
 I(\mathcal P)=\sum_{i,j=1}^k w_iw_j\mathcal H(p_{ij}).
\]
Concavity gives \(0\le I(\mathcal P)\le\mathcal H(p)\) and shows that
refinement can only decrease \(I\).

\paragraph{Decomposing a product.}
For the current partition, split \(\prod_{i=1}^k V_i\) into boxes
\(\prod_i W_i\), beginning with the whole product. Give each box its
mass under the uniform product measure. Call it good if all pairs
\((W_i,W_j)\), \(i<j\), are \(\sigma\)-regular in \(G\). Here regularity
means that restricting each of the two sets to a subset of relative
size at least \(\sigma\) changes the edge density by at most \(\sigma\).

While the bad boxes have total mass greater than \(1/8\), split each
bad box using one offending pair and the two subsets witnessing its
irregularity. Partition each of the two coordinates according to
membership in its witness set. This gives at most four nonempty boxes.
For each pair of coordinates the mean of the new densities, weighted
by relative mass, equals the old density. Hence the mean square cannot
decrease. For the offending pair the conditional variance exceeds
\(\sigma^4\), since one subbox has relative mass at least \(\sigma^2\)
and its density differs from the old one by more than \(\sigma\).
Thus the mass-weighted sum of squares over all unordered pairs of
coordinates increases by more than \(\sigma^4/8\) per round. It is
bounded by \(k^2\). At termination there are at most
\[
                 B=B(k)=4^{\lceil 8k^2/\sigma^4\rceil}
\]
boxes. Any box with \(|W_i|<|V_i|/(8B)\) for at least one \(i\)
has mass less than \(1/(8B)\). Consequently, with probability at least
\(3/4\) a box chosen according to mass is good and satisfies
\begin{equation}\label{ent:mass}
                    |W_i|\ge |V_i|/(8B)\quad(1\le i\le k).
\end{equation}
Within each \(V_i\) refine by membership in the \(i\)-th coordinates
of all the boxes. The resulting partition \(\mathcal P'\) has at most
\(k2^B\) parts.

\paragraph{The cost of rounding.}
For \(i\ne j\), let \(z=p_{ij}\) and let \(y\) be the density on
\(W_i\times W_j\) in the random box. Then \(\mathbb E y=z\). For
\(0<z<1\) set
\[
  D(y\Vert z)=y\ln\frac yz+(1-y)\ln\frac{1-y}{1-z},
\]
with continuous extension in \(y\). If \(z\) is \(0\) or \(1\), we
have \(y=z\) almost surely and set \(D(z\Vert z)=0\). We have
\(\mathbb E D(y\Vert z)=\mathcal H(z)-\mathbb E\mathcal H(y)\).
Conditional on the box containing a uniform product point, its
coordinates are independent and uniform there. The mean density
between their refined parts, given that box, is \(y\). Thus concavity,
including the nonnegative contribution to the drop from the diagonal
coarse pairs, gives
\begin{equation}\label{ent:drop}
 \sum_{i\ne j} w_iw_j\mathbb E D(y_{ij}\Vert p_{ij})
   \le I(\mathcal P)-I(\mathcal P'),
\end{equation}
where \(y_{ij}\) denotes the corresponding box density.

If \(y<\rho\), delete all edges between \(V_i,V_j\). If \(y>1-\rho\),
add all missing edges there. Otherwise leave the pair alone.
The fraction of entries changed on \(V_i\times V_j\) is at most
\(2\rho+8D(y\Vert z)\). Indeed, for \(0<z<1\) and \(y\le z/2\),
\[
 D(y\Vert z)=\int_y^z \frac{r-y}{r(1-r)}\,dr
      \ge \frac{(z-y)^2}{2z}\ge\frac z8 .
\]
This covers the deletion case when \(z>2\rho\), and the addition case
follows by complementing both densities. The endpoint cases have zero
cost.

If \(I(\mathcal P)-I(\mathcal P')\) exceeds \(\epsilon/1000\),
pass to \(\mathcal P'\) and repeat, keeping the graph unchanged. This
happens at most \(1000\mathcal H(p)/\epsilon\) times. At the first
smaller or equal drop, the expected number of ordered entries changed
between distinct parts is at most
\[
               (2\rho+8\epsilon/1000)n^2=0.028\epsilon n^2 .
\]
We can therefore choose a good box satisfying~\eqref{ent:mass} for
which this cost is less than \(\epsilon n^2/4\).

\paragraph{Editing the individual parts.}
Apply these changes. Isolate all vertices of parts with
\(w_i<\epsilon/(100k)\), at an additional cost of at most
\(\epsilon n^2/100\). For the other parts, we have
\[
              |W_i|\ge un,\qquad u=\frac{\epsilon}{800kB}.
\]
Suppose \(un\ge\max(R_0,4v^2)\). Every \(R_0\)-set in the original
\(G[W_i]\) contains a clique or an independent set of size \(v\), by
the elementary Ramsey bound. Counting these \(v\)-sets in all
\(R_0\)-sets, we find that for one of the two types at least a
\(1/(2\binom{R_0}v)\) fraction of the \(v\)-sets have this type.
Make the whole coarse part \(V_i\) a clique or an independent set
accordingly. The total cost is at most
\[
       \frac{n^2}{2}\sum_i w_i^2
       \le \frac{n^2}{2}\left(\frac1{k_0}+\frac1n\right)
       \le\epsilon n^2/100.
\]
Here \(n\ge k_0\), and the maximum part size has never increased.
If we draw any positive number of vertices up to \(v\) independently
and uniformly from \(W_i\), the probability that they are distinct
and induce this type in the original graph is at least \(c_0\).
For \(v\) draws this follows from the collision bound
\(\binom v2/|W_i|\), and for fewer draws we use a prefix.

\paragraph{Counting in the original graph.}
The edited graph still contains an induced copy of \(H\) since the
total cost is less than \(\epsilon n^2\). Its vertices avoid all
isolated parts. Fix its assignment of vertices to parts. Independently
draw each vertex assigned to \(V_i\) from \(W_i\), with replacement.
Require distinctness and the chosen type within each used part. For
each pair assigned to different parts require the prescribed edge or
nonedge in the original graph. Its corresponding density on the box is
at least \(\rho\) by the editing rule.

In the product of all requirement indicators, replace the cross-part
indicators one at a time by their densities. Each step changes the
expectation by at most \(\sigma\). To see this, condition on all
vertices except the two in that pair. The remaining factors are a
constant in \([0,1]\) times an indicator in the first coordinate times
an indicator in the second. In particular the two internal type and
distinctness conditions separate in this way. Apply regularity if both
indicated subsets have relative size at least \(\sigma\), and otherwise
use their product measure. This argument also applies to a nonedge.
After all replacements the within-part conditions are independent.
Consequently the success probability is at least
\[
             c_0^v\rho^{a_0}-a_0\sigma
             \ge \tfrac12 c_0^v\rho^{a_0}.
\]
Each successful choice is an induced embedding, so
\begin{equation}\label{ent:count}
               N_H(G)\ge\frac{(un)^v c_0^v\rho^{a_0}}{2v!}.
\end{equation}

\paragraph{The order of the graph.}
To make the bounds uniform, iterate the increasing function
\(k\mapsto k2^{B(k)}\) from \(k_0\) for
\(\lfloor1000\mathcal H(p)/\epsilon\rfloor\) steps. Call the result
\(k_*\), and put \(u_*=\epsilon/(800k_*B(k_*))\).
The proof applies with \(u\ge u_*\) whenever
\(n\ge k_0\) and \(u_*n\ge\max(R_0,4v^2)\). Otherwise use
\(N_H(G)\ge1\). Since \(\sigma^{-1}\le k^{O_v(1)}\) throughout,
each iteration increases the iterated logarithm by \(O_v(1)\).
Taking the reciprocal of the density bound in~\eqref{ent:count}
with \(u_*\) in place of \(u\), or using the upper bound on \(n^v\)
in the small-order case, costs only \(O_v(1)\) further iterations.
This proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
If \(H\) has an isolated vertex, then \(\bar H\) has a universal vertex
and has no isolated vertices since \(|V(H)|\ge2\). Apply
Proposition~\ref{ent:density} to \(\bar H,\bar G\) in this case, and
to \(H,G\) otherwise. Complementation preserves the distance and the
number of induced copies. The uniform bound \(\mathcal H(p)\le\ln2\)
now gives the asserted estimate for the infimum over all orders.
\end{proof}

\section{Finite systems of tests}\label{rule:section}

A system is a graph on disjoint \emph{variable groups} of size $m$, with tests on tuples taking one vertex from each of specified distinct groups.
We take each group to be a clique. No test reads edges within a group.
In two reserved groups an $L_t$-bit label is uniformly distributed.
A \emph{certificate} is a pair from these two groups with equal labels, so there are $m^2 2^{-L_t}$ certificates.

A positive test specifies a \emph{conclusion pair} of groups.
A violation has this pair as its only edge.
The negative test is violated by a nonedge between the reserved groups.
A star test specifies a centre and one or more leaves.
A violation has exactly the edges from the centre to the leaves.

For parameters $\gamma,\zeta,t$ call the system \emph{stable} if, in any graph containing it as an induced subgraph, after at most $\zeta m^2/t$ pair edits anywhere, some test has a violation on healthy vertices.
A vertex is healthy if incident with at most $\gamma m$ edits in the whole graph.

\begin{lemma}[Bipartite rule lemma]\label{rule:D}
For integers $D\ge1,k\ge0$ there is an integer $a(D,k)\ge4$ such that for every $\gamma>0$ some $\zeta>0$ works for all sufficiently large integers $t$ as follows.
There is a stable system with at most $a(D,k)$ groups and at most $a(D,k)$ tests, all positive except one negative test.
We may take $m$ any positive multiple of a construction-dependent integer at depth $t$, and
\[
             2^{L_t}\ge T(\lfloor t/2\rfloor+2).
\]
The original graph has the following properties.
\begin{enumerate}
\item The groups have two sides, with no edges between distinct groups on the same side.
The reserved groups are opposite and complete to each other.
Positive conclusion pairs are opposite except in binary tests on one side.
\item Omit at most $k$ groups of a positive test, possibly including either or both conclusion groups.
On taking one vertex per remaining group, if the maximum degree is at most $D$, the only possible edge is the conclusion pair.
If present, it forces a certificate in the remaining tuple.
\end{enumerate}
\end{lemma}

\begin{lemma}[Star rule lemma]\label{rule:S}
There is an absolute integer $a_\star\ge4$ such that for every $\gamma>0$ some $\zeta>0$ gives, for all sufficiently large $t$, a stable system of at most $a_\star$ groups and at most $a_\star$ star tests.
The choices of $m$ and bound on $2^{L_t}$ are as in Lemma~\ref{rule:D}.
Every original violation contains a certificate.
\end{lemma}

Fixed toggles between groups commute with edits.
We may therefore apply the lemmas to transformed systems by undoing the toggles in reading each tuple.

We prove the lemmas together. If there is no healthy violation, the negative test forces edges between healthy vertices of the reserved groups, while the other tests will force nonedges on many such pairs with equal labels. For stars the same conflict is enforced using an extra centre.
First we construct tables of implications forcing equality comparisons, using shorter comparisons as premises.
A table has boundedly many roles, each a uniform finite probability space. A branch or a data value can have many representatives.
We prove stability under suitable error bounds on these spaces, then implement all levels on a bounded number of groups and verify the bounds.

\subsection{Comparisons and data}

Truth means nonadjacency for sign $\mathrm N$ and adjacency for sign $\mathrm E$.
Write $\bar a$ for the opposite sign to $a$.
An implication requires the relation on its conclusion pair whenever those on all other pairs (its premises) hold.
We protect each constantly true premise by a binary implication with that conclusion and no premises.
In the bipartite case all signs are $\mathrm N$.
In the star case, for conclusion sign $\mathrm N$ designate one endpoint as centre, giving its incident premises sign $\mathrm E$ and all others sign $\mathrm N$.
For conclusion sign $\mathrm E$ all premises have sign $\mathrm N$ and a fresh centre will be added in the implementation.
These conventions include protections, with either endpoint suitable for a binary conclusion of sign $\mathrm N$.

A level $i$ request asks for equality of $L_i$-bit payloads at two ordered old roles, opposite in the bipartite case.
Each old role can be an equal mixture of branches, on a fixed side when applicable.
A tuple chooses one point of each role used, so it also chooses a branch at each old role present.
The sign depends only on the branch of the second endpoint.
In each branch the payload and indices
\[
                  k_j\in\{0,1\}^{L_{j-1}},\quad 1\le j\le i,
\]
are independent uniform strings.
New roles have independent uniform indices through level $i$, independent of their local data.
A lower comparison uses a request at $i-1$ on the same points with specified records as payloads, retaining the lower indices.
Extra coordinates are sampled with their conditional laws.
The top request at $t$ has single branches, sign $\mathrm N$ and its original truth overridden to be constantly false.

Choose $L_0$ sufficiently large in terms of $D,k$ in the bipartite case and absolutely for stars.
At a positive level put
\[
 B=L_{i-1},\qquad d=\lfloor B^{1/100}\rfloor,\qquad L_i=2^d\log_2 q ,
\]
where $q$ is the least $2^{2^s}$ with integer $s\ge0$ and $q\ge4d$.
View a payload as $2^d$ elements of $\mathbb F_q$.
In a projection tree a vector with halves $u,v$ has children $u+jv$ for $j\in\mathbb F_q$.
After $d$ steps split the remaining field element linearly into two elements of $\mathbb F_{\sqrt q}$ and repeat the operation over that field, continuing down to one bit.
Each child projection is onto, and two different children determine the parent by solving two linear equations. Thus agreement at two children forces agreement at their parent.
For the branching numbers $q_j$ the leaf count and a propagation bound are
\[
 M=\prod_j q_j=q^{d+1}/2,\qquad
 \prod_j(1-1/q_j)=(1-1/q)^d\prod_{j=0}^{s-1}(1-2^{-2^j})>1/8 .
\]
Indeed the first factor is at least $3/4$ and the factors after $1/2$ in the second product have product at least $1-\sum_{j\ge1}2^{-2^j}\ge1/2$.
Encode an address by the depth and $d+s$ direction fields of $\log_2 q$ bits each, zeroing unused slots and bits.
Use the field of size
\[
 Q=Q_i=2^{(d+s)\log_2 q+\lceil\log_2(d+s+1)\rceil}
\]
for these strings, allowing invalid addresses.
Since $q\le(4d)^2$, $\log Q=O(d\log d)=o(B)$.
For large $L_0$, $Q_i\ge B$, $L_i\ge2B$ and $L_{i+2}\ge 2^{L_i}$, since $(2^{\lfloor B^{1/100}\rfloor})^{1/100}>B+1$.
This gives the tower bound.

\paragraph{A word with local checks.}
Use $N=2M$ positions in eight parts of size $n_0=N/8$.
In each of three layers take $n_0$ parity checks, each using one position per part and together using each position once in that layer.
For an absolute $\alpha>0$ we can ensure every set of $1\le w\le\alpha N$ positions meets more than $w/2$ checks exactly once.
Use independent uniform bijections from checks to positions per part and layer.
For $j=\lfloor7w/4\rfloor$ the probability some such set meets at most $j$ checks is at most
\[
 \binom Nw\binom{3n_0}j(j/n_0)^{3w}
 \le [C(w/N)^{1/4}]^w
\]
by sampling without replacement and $\binom xy\le(ex/y)^y$.
For small $\alpha$ this sums to $o(1)$, splitting at $\sqrt N$.
Among $h>7w/4$ checks with $3w$ incidences, at least $2h-3w>w/2$ meet the set exactly once.

Even parity on all checks leaves dimension at least $N-3n_0\ge M$.
Choose $M$ independent coordinate functionals there and reorder each part to put its chosen positions first.
By a linear right inverse store the leaf bits of $z$ in lexicographic order in these positions of a word $C(z)$, so eight interval endpoints suffice to locate any leaf.
A position record in a specified part consists of a position there, a claimed bit and a tail, totalling $B$ bits since $n_0$ is a power of two with $\log_2 n_0+1<B$.

\subsection{Tables and their original implications}\label{rule:tables}

Put $b=2D+k+3$, $r=k+1$ in the bipartite case and $b=r=1$ for stars.
We verify during construction the following assertion.
For stars suppose all premises originally true.
In the bipartite case omit at most $k$ roles and assume at most $D$ incident false pairs per surviving vertex, counting the conclusion if present.
Then every surviving premise is true.
In either case a surviving false conclusion can only be the old pair of the top request, with equal top payloads.

In the bipartite case an equality block compares $b$ records on each side on all cross pairs.
Under the preceding assumptions all surviving records agree even with one comparison skipped.
Indeed each side retains at least $2D+3$ records, so any two on one side have a common success, and there is a cross success.
To \emph{extend} a lower comparison add $b-1$ fresh roles per side with uniform $B$-bit records as local data, using lower comparisons throughout the resulting block.
For stars an extension just means the single comparison.

At level zero take the old pair as conclusion.
In the bipartite case add $b$ witnesses per side with uniform $L_0$-bit strings and compare all cross pairs except the old pair directly for equality of strings, reading the old payloads as strings.
In the star case provide a witness per possible sign $a$ of the old pair, using just the corresponding witness with a uniform string and direct comparisons to the first and second role of signs $\bar a,\mathrm N$ respectively.
For a star with sign $\mathrm N$ use the first endpoint as centre.
Thus the old payloads agree whenever both endpoints survive under the stated assumptions.

\paragraph{Primary pairs.}
At a positive level take $g$ primary roles including the old roles, equally divided between sides when applicable.
Each new one has a uniform payload as its local data.
Call the old pair the root pair and make it active in its given order and sign.
Give each other pair either an active state or a constantly true state, each with fixed sign.
Only opposite pairs can be active in the bipartite case.

For each ordered active pair $U,V$ and applicable sign $a$, use two disjoint collections of new witnesses avoiding $U,V$.
Each collection has $b$ roles $W$ and $b$ roles $X$. Where sides apply, $W$ is opposite $U$ and $X$ opposite $V$.
Require that the other active pairs on all these roles are exactly all
\[
                        UW,\quad WX,\quad XV
\]
within each collection.
For stars every pair in this pattern except $UV$, active or constant, must have the premise sign for this conclusion, using centre $U$ if $a=\mathrm N$.
These requirements are possible for large fixed $g$.
Give eligible nonroot pairs independent uniform states, two choices in the bipartite case and four for stars.
For each pair, order and sign there are linearly many disjoint trials on new witnesses of constant positive success probability, independent conditional on the pair.
A union bound over $O(g^2)$ choices suffices.
Nonroot active pairs may be ordered arbitrarily.

Use in $k_i$ one independent vector of $\mathbb F_Q^\ell$ per primary role name, where $\ell=3(b+1)+40$, possible since $g\ell\log_2 Q=o(B)$.
Each active pair reads as address the dot product of its vectors for each other, except the root pair always reads the root.
Truth means a valid address and equal projections there, with the top override as before.

\paragraph{Internal implication.}
Take $UV$ as conclusion.
Require its address internal and the other active pairs in each collection to read a common child of that address, different for the two collections.
These conditions will be enforced by extra roles below.
Use all the indicated pairs except $UV$ as premises.
In the bipartite case, under the conditions, surviving $W,X$ projections in each collection agree by the equality block argument, as does each surviving endpoint since it has more than $D$ opposite witnesses.
For stars the three active premises in each collection give this agreement directly.
Thus all surviving premises pass and two surviving endpoints agree at the parent.
In subsequent star implications with first endpoint $U$ again use centre $U$ whenever the conclusion sign is $\mathrm N$.

\paragraph{Leaves.}
In each part take $b$ position roles per side in the bipartite case, or for stars one per $\sigma\in\{\mathrm N,\mathrm E\}^g$, with a uniform position record as local data.
A primary role $U$ accepts a position when the bit matches $C(z)$ for its payload $z$, using opposite positions in the bipartite case and sign $\sigma_U$ for stars.
For $UV$ as conclusion and any part require its address a leaf and the positions used to be its designated position.
In the bipartite case use all $2b$ position roles there, with lower comparisons of their full records across sides and acceptance by the endpoints of all opposite positions.
For stars use both acceptances of one position with $\sigma_U=\bar a$, $\sigma_V=\mathrm N$.
Again surviving position records agree, and each surviving endpoint accepts all applicable positions since in the bipartite case it accepts at least one.
This gives agreement at the leaf if both survive.
The overridden pair always addresses the root.

\paragraph{Parity.}
For acceptance by $U$ of any target position role as conclusion of sign $a$, use an implication per layer.
Take $r$ check roles of this layer on the side of $U$, or for stars one check role specific to the layer and sign $a$.
Each has as local data a uniform check number in its layer, a uniform even assignment of eight bits and $8b$ independent uniform tails, one per part and copy.
Use just the target in its part.
In each other part use all $b$ positions opposite $U$, or one of sign $\bar a$ for stars.
Require $U$ to accept these nontarget positions.
For each selected role require extended lower comparisons of its record to each check role's record for it, formed from the position specified by the check, the assigned bit and corresponding tail.
These records are marginally uniform since each position occurs once per layer and each bit is uniform.
The comparisons are fixed when reusing a check role across targets.
For stars the constant relation from $U$ to the check role has sign $\bar a$.

Some check role survives.
Its comparisons to every surviving position pass by extension, or directly for stars.
A surviving $U$ accepts all surviving positions in each nontarget part, since their bits and positions coincide and in the bipartite case more than $D$ survive.
Even parity forces acceptance of a surviving target.
With $U$ absent there is no acceptance pair left.

\subsection{Enforcing the address conditions}\label{rule:computation}

The internal and leaf conditions have Boolean circuits of size $O_b((d\log d)^5)=o(B)$ on $O_b(d\log d)$ used input bits.
Field products are bilinear in binary coordinates.
Enumerate depths to check padding, prefixes and child directions.
Concatenate directions of actual widths for the leaf rank and use comparisons and subtraction with the interval endpoints.
The codeword itself is needed only for acceptance.

Enforce each condition solely by premises.
Use $r$ disjoint verifications per such implication sharing the primary and position inputs, one full $B$-bit string each, namely $k_i$ or the position record.
They are specific to the implication and its sign, independent of any choice of old branches.
In each verification take a separate sender for each input, comparing its uniform input to the source by an extended lower comparison.
In the bipartite case the $b-1$ extra roles on the sender side count as additional senders, and those on the source side as input copies.
Only the first sender computes.
For stars the comparison sign is $\mathrm E$ when the source is the centre and $\mathrm N$ otherwise.
All lower comparisons other than those incident to a centre have sign $\mathrm N$.

We detail the computation because we need uniform distributions even conditional on fixed valid inputs.
Work over $\mathbb F_4$ with three parties indexed by its nonzero elements $\xi_j$.
Evaluate using additions, products and constants, with $1+x$ for negation.
Each fresh slope below is independent uniform.
\begin{enumerate}
\item The sender of each used bit $v$ sends $v+\xi_j u$ to party $j$ using a fresh slope $u$ per bit.
Thus parties hold evaluations of a linear polynomial with constant $v$.
Additions and constants are local.
\item For a product with shares $a_j,c_j$, party $j$ sends to party $h$
\[
                      \lambda_j a_j c_j+\xi_h u_j
\]
with fresh slope per party and gate, where $\lambda_j$ are the interpolation weights at zero for degree at most two.
Compute self-messages locally.
Summing the three terms gives shares of the product by interpolation.
\item Add to each output share the sum of messages $\xi_h u_j$ from the three parties, again with fresh slopes, obtaining $w_h$.
Compare between each pair of parties the list of mutual messages in both directions in fixed order, appending at end $j$ the value $(w_j-1)/\xi_j$.
Between a sender and a party compare their list of transmitted shares.
\end{enumerate}

In free local data each party's core consists of its slopes and all incoming messages from others as independent uniform coordinates.
Senders take uniform inputs and slopes.
Compute outgoing messages in circuit order.
Pad each list at each end with a separate independent uniform tail to $B$ bits and use extended lower comparisons.
In the bipartite case represent each party by two roles on opposite sides, comparing their cores by a further extended comparison with separate padding.
For each list use one opposite pair of representatives, including the actual sender where applicable.
Only these representatives need its tails.
All records fit by the size bound.

Matching records enforce a correct computation by induction on gates.
The final ratios agree precisely for output one.
In the bipartite case all surviving comparisons pass by extension and one verification has no omitted extra role.
An omitted input source there has a virtual input supplied by its senders.
This proves the required conditions even with omissions, and finishes the verification of original implications.

We record the distribution checks.
\begin{itemize}
\item In free data every lower record is uniform.
In a mutual list, incoming messages are free and each outgoing message to that party has a fresh mask.
The final ratio still contains the independent final incoming term from the third party.
\item At fixed valid inputs sample the actual computation with independent slopes, matching cores and fresh common tails on compared records.
Give extension roles the matching records.
Senders and input copies have their laws conditional on their inputs.
Each computing role has its unconditional law, since given the past and its own slopes, successive incoming messages have independent fresh masks.
Each list is also marginally uniform, as both directions have fresh masks and the common final ratio still has the third party's independent last slope.
Hence the extra roles extending core and list comparisons have their unconditional laws.
\end{itemize}

All remaining pairs in an implication are protected true constants with the prescribed signs.
This is consistent.
Primary pairs have fixed states apart from the root.
Position pairs in bipartite parity implications are on one side, so they cannot conflict with leaf comparisons.
Primary-to-position and primary-to-check signs are fixed by role.
Verification roles are specific to an implication and among their comparisons only those to input sources can involve a centre.
The root pair is never a premise since all witnesses are new.

\paragraph{One request per primary input.}
Combine all lower comparisons from a given primary role to its senders into a single request.
The first role keeps its branches with payload $k_i$.
The second is the equal mixture of all its senders with their inputs.
The sign depends only on the sender.
Prescribe these comparisons for \emph{every} old branch and sender, even when they never occur together in that implication.
Each other comparison uses a separate single-branch request, including input copies compared to senders.
Thus there is a fixed bound $J$ on branches per endpoint.
An old mixture keeps its size and the other endpoint is formed from a bounded list of single roles.

\subsection{Stability in the tables}\label{rule:logical}

Consider a finite family of requests closed under the lower requests, keeping the same endpoint spaces, lower indices, good points and edited relations branch by branch.
Assume the following for positive constants specified below.
\begin{enumerate}
\item All implications hold on good points for the edited truth values, including the protections.
\item In each role the fraction of points outside the good set is at most $p_0$.
For each new role $Y$ at level $i>0$ there is an exceptional set $S_Y$ of local data.
Off it the conditional failure of goodness given the local data is at most $\kappa$.
In any table at level $i$, $\sum_Y\Pr(S_Y)\le A_i$, where $\sum_{i=1}^t A_i\le\omega$.
\item Each good point has at most a fraction $\lambda$ of changed pairs towards any other role in the table.
\end{enumerate}

For every request at level $i$ we prove we may exclude at most an $\eta_i$ fraction of payloads and, per remaining payload at each endpoint, at most a $\beta_i$ fraction of index strings $(k_1,\ldots,k_i)$ simultaneously for all branches, so that all good pairs with a common remaining payload and any remaining indices at the two endpoints have true edited relation.
For a sufficiently large fixed $C$ covering all table sizes and fixed factors below, and small $\vartheta>0$, start with $\eta_0=\beta_0=0$ and use
\[
 \eta_i=A_i,\quad \tau_i=(A_i+C\eta_{i-1})/\vartheta,\quad
 \beta_i=\beta_{i-1}+\eta_{i-1}+\tau_i+C Q_i^{-36}.
\]
At level zero choose witnesses matching the common payload successively, good and avoiding edits to both endpoints and earlier witnesses, possible since $2^{-L_0}>p_0+(2b+2)\lambda$.
The implication forces the conclusion.

At level $i>0$ put $\eta=\eta_{i-1}$, $\beta=\beta_{i-1}$ and
\[
                 Z=\kappa+A_i+C(\eta+\beta),\qquad P=Z+\tau_i .
\]
A point is qualified if good and avoiding both the payload and corresponding index exclusions for all its lower comparisons.
By induction matching records at qualified endpoints pass those comparisons.

\paragraph{Fixed inputs.}
For each new nonprimary role mark local data in $S_Y$ or giving an excluded payload in any lower request.
The total marked probability over such roles is at most $A_i+C\eta$ by uniformity of each record.
Off marked data the conditional failure of qualification is at most $\kappa+C\beta$ by independence of the lower indices.
Thus each nonprimary role fails with probability at most $Z$.
At senders and input copies forbid inputs with conditional marked fraction exceeding $\vartheta$.
Their forbidden fractions sum to at most $\tau_i$.
At any other fixed input the failure probability is at most $\vartheta+Z$.

Call a primary or position point usable if qualified and its input allowed by all associated senders and input copies.
Positions fail usability with probability at most $P$.
For primaries, apart from goodness the index loss is at most $\eta+\beta+\tau_i$, independent of payload and branch, since only the combined request uses this primary as a lower endpoint.
For fixed usable points satisfying an internal or leaf condition sample the verifications as above.
Computing and extension roles have their unconditional laws, except for senders and input copies sampled at allowed inputs.
Since $C(\vartheta+Z)<1$, all can be made qualified.
This supplies all verification premises by the matching records and protections.

\paragraph{Recovering the leaves.}
Let $\nu=1/(100b)$, and let $u_0$ be the number of position roles per part, $2b$ or $2^g$.
For a good primary point $x$ of payload $z$ let $S(x)$ comprise the positions where in some applicable role, conditional on that position and the correct bit of $C(z)$, edited rejection by $x$ has probability greater than $\nu$.
The fraction in each part is at most $2u_0\lambda/\nu$ by the row bound and original acceptance of the correct bit.

Fix a check, an even assignment and a parity implication using its layer.
Choose the check roles with this number and assignment, giving them identical random tails, independent across parts and copies.
Supply the matching records to the selected positions and comparison extensions.
Sample remaining data independently conditional on these choices.
The position points are independent in their specified position and bit classes.
On averaging over check number in the layer and even assignment every sampled role is marginally uniform.

Call a check bad if for some assignment and implication the probability that at least one sampled point fails qualification exceeds $\nu/2$.
This definition is independent of $x$.
The set $D_0$ of bad checks satisfies $|D_0|/N\le C Z/\nu$ by averaging and a union bound over $128$ assignments and boundedly many role choices.
Every check meeting $S(x)$ once is bad.
Indeed use the target role witnessing this intersection and the assignment from $C(z)$.
All nontarget roles have rejection probability at most $\nu$ here.
By independence the probability of rejection of just the target is greater than
\[
                    \nu(1-\nu)^{7b}>\nu/2 .
\]
If the check were good, this event would be possible with all sampled points qualified, contradicting the parity implication with $x$ by the matching records.

A check meeting a union of sets $S(x)$ once meets a constituent once.
Take $2u_0\lambda/\nu<\alpha/2$ and $|D_0|<\alpha N/4$.
Adding the sets successively, a first union larger than $\alpha N/2$ would have size at most $\alpha N$, contradicting expansion.
Thus the total union has size at most $2|D_0|$ by expansion.

Discard that union and also positions with conditional unusable fraction above $1/(10b)$ for some bit and role.
The latter number is at most $20bu_0 NP$ by averaging.
Hence the discarded fraction of designated leaves is at most
\[
                         4|D_0|/N+40bu_0P<1/8 .
\]
For usable primary endpoints of common payload $z$ whose active pair addresses a remaining leaf, use its correct bit and sample a common uniform tail for all position roles of that leaf implication, then other data conditionally.
Loss to unusability or rejection is at most $2b(1/(10b)+\nu)<1$, counting both acceptances also in the star case.
Thus one choice gives usable accepted points with matching records.
The verified condition and leaf implication force the active relation true.

\paragraph{Internal propagation.}
Exclude payloads in $S_Y$ for any new primary role, losing at most $A_i$.
Fix a remaining $z$.
In any new primary role $W$ the set of $k_i$ supporting a usable point of payload $z$ has density at least $1-\kappa-\eta-\beta-\tau_i\ge0.95$.
We wish to prescribe the dot products with $W$ from $1\le j\le b+1$ other distinct primary roles, all equal to some address $p$.
A tuple of their nonzero vectors towards $W$ specifies a fibre of measure $Q^{-j}$, as different vector coordinates of $W$ are used.
Call the tuple bad if the support density in this fibre is below $0.7$.

Take a maximal family of bad tuples pairwise nonproportional in every component.
Their fibre indicators multiplied by $Q^j$ have mean one and variance at most $Q^j$ and are pairwise independent by linear independence in each component.
For family size $f>0$ their average differs from one in inner product with the support indicator by at least $0.25$, giving $f\le16Q^j$ by Cauchy--Schwarz.
Exclude in each component the zero vector and all scalar multiples of the vectors used there.
This hits every bad tuple by maximality.
Union over addresses and role choices.
In each primary role the excluded current indices have fraction
\[
                   \le C Q^{b+3-\ell}\le C Q^{-36}.
\]
Even in a prescribed fibre this exclusion at the witness costs at most $C Q^{2b+4-\ell}<0.1$.
Hence for prescribing points outside the exclusions we can choose a usable witness outside them as well.

Use only usable primary points of payload $z$ outside these exclusions.
Call a node occupied if some active pair on these points reads its address and has false edited relation.
An occupied internal node cannot have two unoccupied children.
Take a pair witnessing occupancy.
At each child first choose all $W$ prescribing their products with $U$, then each $X$ prescribing its products with $V$ and the $b$ chosen $W$.
Nonoccupancy gives all active premises, the condition is verified and constants are protected, contradicting the implication.
Occupancy at the root would therefore propagate to more than $M/8$ leaves by the branching product, impossible.
This proves the induction with the stated index loss.

All table sizes are bounded before choosing $L_0$ since the circuit data use a fixed number of roles.
Fix $C$, then $\vartheta$ sufficiently small.
As $Q_i\ge L_{i-1}\ge2^{i-1}L_0$ and
\[
 \max_i\beta_i\le (1+(1+C)/\vartheta)\omega+C\sum_{i\ge1}Q_i^{-36},
\]
we may take $L_0$ large and $\omega,\kappa$ small so that $Z,P$ meet every required bound and $\eta_i,\beta_i<1/100$.
Finally take $p_0<1/100$ and $\lambda,p_0$ sufficiently small for the level zero and position estimates.

\subsection{Implementation on boundedly many groups}\label{rule:physical}

Use $P_0$ colours, one main variable group per colour, assigning sides in the bipartite case.
Reserve two for the top pair, opposite when applicable.
Take sufficiently many ordinary colours on each required side for all new roles of any one table after avoiding any $2J$ old colours.
Each main group carries independent uniform data with equal multiplicities, as follows.
\begin{itemize}
\item All $k_1,\ldots,k_t$ and a top payload, used as the label in the reserved groups.
\item At each positive level $i$, a local block $a_{i,Y}$ for each possible new role name $Y$ in the table design.
Names include any required sign choices and are independent of ancestry and colours.
A primary block is just a payload.
\item A short vector for every other colour, specified below.
\end{itemize}
At level $i<t$ the possible payload functions are $k_{i+1}$ and the records supplied by nonprimary local blocks at level $i+1$ to lower comparisons.
Their names come from a bounded list and they are uniform independently of the lower indices through $i$.
Use $k_1$ for level zero witnesses.

Describe old roles by colours and payload functions with signs on the second role.
Allow up to $J$ distinct ordinary colours in a mixture and single colours otherwise.
Use disjoint old colour sets, respecting sides, and allow both reserved colours together only in the top request.
Assign new roles in fixed order to distinct ordinary colours avoiding the old ones.
The lower requests still have these forms.
In particular a combined request uses at most one reserved colour.

\paragraph{Pair codes.}
Set
\[
 R=2^{h+\lceil\log_2(t+1)\rceil},\qquad d_0=4P_0,\qquad l=2d_0+1
\]
with $h$ large and fixed.
Short vectors are uniform in $\mathbb F_R^l$.
The code of a pair in different colours is the dot product of their vectors for each other, read as an $h$-bit head and a level number.
Ignore same-side pairs in the bipartite case and always skip the reserved pair, which is complete.

For equality at a request root the head specifies only the two payload function names in colour order and the sign on this concrete branch pair.
Every lower comparison uses exactly this code at the lower level, even on the extra branch combinations of a combined request.
For other relations encode the table type, its old endpoint descriptions including signs, the role pair and the branches used by this pair.
The choice of a branch absent from the pair never affects the code.
All descriptions come from fixed finite lists.
Use distinct nonzero heads, including for equality, fixing $h$ accordingly.
Each code used on a colour pair therefore specifies its adjacency uniquely.

\paragraph{Testing lists of codes.}
In the bipartite case we implement protections of same-side pairs solely by the unconditional binary tests below. They receive no templates.
For every other implication, including the remaining protections, and applicable branch choice require the prescribed codes on all relevant main pairs including the conclusion, with the skips above.
For top and zero tables use fixed levels.
For intermediate tables a single template per type requires some common $1\le i<t$, with the prescribed heads and level numbers $i$ or $i-1$ as appropriate.
There are boundedly many templates.

Put $s_0=\lfloor(\log_2 t)/50\rfloor$. Split each short vector coordinate into blocks of $s_0$ bits, padding the last block with zeros.
There are boundedly many per template.
The list check is a bounded circuit of gates reading at most two blocks and outputting one by arbitrary functions.
Indeed each block of a dot product is the exclusive-or of boundedly many functions of pairs of blocks by binary bilinearity.
Recover $i$ from one level field, adding one if necessary, and check range, heads and all other levels by block comparisons and arithmetic with carries.
An empty list has constant output one.

Use private auxiliary variable groups for each template, with labels for input blocks, gates and a final constant one.
Each input block has a single label even on reuse.
Each gate label gives its inputs and correct output, using at most $3s_0$ bits.
Use uniform allowed labels respecting padding.
Check equality along wires, including the final comparison to one, and check input labels against the corresponding main blocks.
Multiple checks on one pair are conjoined.
Compatible labels exist precisely when the circuit accepts.

In the bipartite construction give every label $b$ groups of copies on each side.
Check equality of copies across sides.
Check each wire on all opposite pairs of copies, and each main input against all opposite copies of its label.
On cross pairs involving auxiliaries within the template put a nonedge for success and an edge for failure, with empty conjunctions successful.
Use a positive test with the original conclusion.
Keep all distinct same-side groups anticomplete and protect each such pair by an unconditional binary positive test.
Add the negative test on the reserved groups.

For stars use one group per auxiliary label.
Every pair involving an auxiliary label within the template carries a check, with the empty conjunction always successful.
For conclusion sign $\mathrm N$ use the designated centre, giving checks incident to it sign $\mathrm E$ and all others sign $\mathrm N$, with truth meaning success.
For conclusion sign $\mathrm E$ give all checks sign $\mathrm N$ and add a private centre complete to the whole template.
Use the resulting star test.
Also use a star on the two reserved leaves and a private centre complete to both.

All groups added to a template are private to it apart from unconditional same-side protections.
Choose remaining adjacencies arbitrarily subject to the side and internal conventions.
All distributions are rational and realizable at any common multiple of the denominators.
Group and test counts are bounded independently of $t,\gamma$.

\paragraph{Original tuples.}
An original star violation certifies the list and violates the implication.
The reserved-leaf star cannot occur.
In the bipartite case the same-side binary tests have no original edges.
For any other positive test under the omissions and degree bound of Lemma~\ref{rule:D}, surviving copies of each label agree by the equality block argument.
A wrong wire or surviving main input would give more than $D$ failures at a surviving vertex.
Thus every surviving pair involving an auxiliary is a nonedge and the circuit accepts.
For omitted main vertices the labels supply consistent virtual input blocks.
Consequently a common level works with the required codes on all surviving main pairs.
The original implication assertions of Section~\ref{rule:tables} now give the required nonedges and, in both constructions, force equal labels at the reserved vertices whenever the conclusion survives and is false under the specified hypotheses.

\subsection{Simultaneous selection after edits}\label{rule:slices}

Fix $\gamma>0$ and suppose at most $\zeta m^2/t$ edits leave no healthy violation.
Set aside in each main colour $c$ the set $B_c$ of points with any zero short vector or edit degree above $\lambda m/(2R)$.
Then
\[
                 \sum_c |B_c|/m\le 4\zeta R/(t\lambda)+o(1).
\]
All other main points are healthy for large $t$.

On any main tuple outside these sets with correct codes, fix accepting auxiliary labels and sample one independent uniform vertex of each assigned label, including any added centre as a one-label group.
These label classes have size at least $m2^{-3s_0}$.
Probabilities of an unhealthy auxiliary, an edited main-to-auxiliary pair and an edited auxiliary pair are bounded respectively by
\[
     2\zeta 2^{3s_0}/(\gamma t),\qquad
     \lambda 2^{3s_0}/(2R),\qquad \zeta 2^{6s_0}/t .
\]
All are $o(1)$ with boundedly many events.
Thus each such tuple separately satisfies the edited implication, since any violation could be extended.
Unconditional same-side protections hold directly.
The reserved groups remain complete outside the sets by the negative test or the extra star.

\paragraph{Slices with prescribed codes.}
For each $c<d$ choose an independent uniform invertible $l$ by $l$ matrix $G_{cd}$ over $\mathbb F_R$.
A seed for a colour lists one nonzero scalar per other colour.
With seeds $z,w$ restrict the two vectors for the shared direction to
\[
 G_{cd}(z_d,x,0)^{\mathsf T},\qquad
 G_{cd}^{-\mathsf T}(w_c,0,y)^{\mathsf T},\qquad x,y\in\mathbb F_R^{d_0},
\]
with zero blocks of length $d_0$.
Taking the product of these restrictions and leaving all other data free defines a uniform slice $U(c,z)$ for each colour and seed.
The code between the two slices is constantly $z_dw_c$.

For any $[0,1]$-valued function on a colour its mean on a specified slice differs from its full mean in expected square by $O(R^{-d_0})$.
This also holds with other data fixed, varying just the vectors.
Indeed in each direction one image is uniform nonzero.
Two independent free parameters agree with probability $R^{-d_0}$, and otherwise the vectors are linearly independent by the fixed nonzero first coordinate.
Their images are then uniform ordered linearly independent vectors.
Conditioning a uniform pair on independence costs $O(R^{1-l})$ in total variation.
Take products over the fixed number of directions and compare first and second moments.

For $u$ in a specified source slice $U(c,z)$ compare the edited fraction of its row on $U(d,w)$ to that in colour $d$ conditional on dot product $a=z_dw_c$.
The latter is at most $\lambda/2$ for $u\notin B_c$ since the condition has measure $1/R$.
The expected squared difference, averaging matrices and uniform $u$ in its slice, is again $O(R^{-d_0})$.
Fix source parameters and data and condition only on the images of this one source vertex.
In the shared direction a target image is uniform on the affine hyperplane of product $a$, two distinct parameters giving uniform ordered distinct points.
Indeed in coordinates taking the source to the first basis vector, its stabilizer contains
\[
 \begin{pmatrix}1&r\\0&A\end{pmatrix}
\]
for all rows $r$ and invertible $A$.
Inverse transposes act on $(a,v)^{\mathsf T}$ by $v\mapsto A^{-\mathsf T}(v-ar^{\mathsf T})$, giving all invertible affine maps since $a\ne0$.
Reversing colour order interchanges matrix and inverse transpose.
Conditioning on distinct target points costs $R^{1-l}$.
Other target directions retain independent unrestricted matrices, so the same moment comparison applies to the row indicator.

On each $U(c,z)$ discard also the set $F_{c,z}$ of points with row deviation above $\lambda/2$ towards any slice of any other colour.
Summing over ordered slice pairs gives
\[
 \mathbb E_G\sum_{c,z}\Pr_{U(c,z)}(F_{c,z})
       =O_\lambda(R^{2(P_0-1)-d_0})=o(1).
\]
For all data $a$ apart from the short vectors let $h_c(a),h^G_{c,z}(a)$ denote the conditional fractions in $B_c$ on the full colour and slice.
The first squared deviation bound gives
\[
 \mathbb E_G\mathbb E_a\max_z |h^G_{c,z}(a)-h_c(a)|
 = O(R^{(P_0-1-d_0)/2})=o(1)
\]
by bounding the maximum by the square root of the sum of squares.
Fix matrices making both total errors $o(1)$.
The good points outside $B_c\cup F_{c,z}$ on each slice have edited row fractions at most $\lambda$ towards every slice of another colour.

Let $g_c(a)$ be the maximum over seeds of the conditional fraction outside the good set given $a$.
Thus $\bar g_c=\mathbb E g_c\le |B_c|/m+o(1)$.
For independent local blocks $a_j=a_{i,Y}$ write $g_{c,j}=\mathbb E[g_c\mid a_j]$.
Their centred versions are orthogonal with inner products against $g_c-\bar g_c$ equal to their squared norms.
Hence
\[
 \sum_j\operatorname{Var}(g_{c,j})\le\operatorname{Var}(g_c)\le\bar g_c .
\]
When $\bar g_c<\kappa/2$ the exceptions $\{g_{c,j}>\kappa\}$ have total probability over $c,j$ at most $4\kappa^{-2}\sum_c\bar g_c$.
These exceptions work on every slice since maximization preceded conditioning.
Only the independent local blocks enter this sum.
The same indices $k_i$ can be used throughout a level.
As $R/t$ is bounded, choose $\zeta>0$ small enough to obtain $\bar g_c<\min(\kappa/2,p_0)$ and total exception probability at most $\omega$ for large $t$.
Its level $i$ contribution serves as $A_i$, since a table uses distinct colours for new roles.

\paragraph{Completing the family.}
Include every allowed request with seeds giving the equality codes on all its concrete branch pairs, taking arbitrary seeds on the reserved top pair.
Choose seeds for fresh colours to realize all required codes, including all branch combinations in combined requests.
Each concrete pair has a separate direction.
Divide the prescribed nonzero code by the fixed scalar if one end is fixed, and set one end to one first if neither is fixed.
Free directions may use any nonzero scalar.
Among fixed colours only the root comparisons are relevant, since branches of one role never occur together.
Choices of absent branches never change a required code.
Thus the whole table is realized with its lower requests in the family and precisely the same endpoint spaces, indices, records, good sets and edited relations.
Equal mixtures preserve the required bounds.

All hypotheses of Section~\ref{rule:logical} hold.
Choose a uniform common top payload and sample independently from the reserved slices conditional on it.
Each marginal is uniform, so the probability of a failure of goodness or an exclusion is at most $2p_0+\eta_t+2\beta_t<1$.
Some good pair must therefore have true edited relation of sign $\mathrm N$, contradicting the forced edge.
This proves both rule lemmas.

\section{From tests to induced copies}\label{sec:projection}

Vertices with equal closed neighbourhoods are \emph{true twins},
and those with equal open neighbourhoods are \emph{false twins}.
The former form clique classes, the latter independent classes.
A vertex with a true twin cannot have a false twin, as is seen by
considering the three vertices. Write $F$ for the graph on the true
classes of $H$, adjacent classes being complete to one another.
Thus $F$ is an induced subgraph of $H$ obtained by taking a transversal,
and has no true twins. If $\omega(H)\le b$, then
$u=|V(F)|\ge h/b$.

Use a system of Section~\ref{rule:section}, allowing the fixed toggles
between groups described there. Make each group a clique. For each
test mark distinct vertices of $F$, one for each of its groups, so
that the graph on the marks is the violation pattern, including any
toggles. We call the unmarked vertices \emph{private positions}.
The choice of marks may differ from test to test.

A \emph{projection} for a test is a map $g:V(F)\to V(F)$ with
the following properties. We call the preimages of a position its
occupants.
\begin{itemize}
\item Each private position has at most one occupant. For two
distinct vertices with at least one image private, their adjacency
equals that of their images.
\item The occupants of the marks have distinct representatives in
the corresponding variable groups, inducing exactly the graph
on those occupants in the source $F$.
\end{itemize}
The representatives are part of the projection. It contains a
certificate if they do. Marks may be empty and each has at most
$b$ occupants.

\begin{lemma}\label{lem:projection}
Fix $a,b\ge2$ and suppose $\omega(H)\le b$ and $h$ is sufficiently
large in terms of $a,b$. Suppose for all sufficiently large depths $t$
we have such a system and marks with at most $a$ groups and $a$ tests,
stable with $\gamma=1/2$ and some $\zeta>0$ independent of $t$,
with $2^{L_t}\ge T(\lfloor t/2\rfloor+2)$.
If every projection for every test contains a certificate, then
$L_H(\epsilon)=\Theta_H(1/\epsilon)$.
\end{lemma}

The issue is that a marked position may require a whole true class
after edits. To keep cliques available we make an independent set
in a variable group dangerous in its own right. We first record
an observation used to ensure that this precaution creates no
extra copies in the original graph.

\begin{lemma}\label{prot:orbit}
Let \(\omega(J)\le b\) and let \(C_1,\ldots,C_s\) be disjoint pairs
of true twins in \(J\). Choose \(x_i\in C_i\) and let
\(S=\{x_1,\ldots,x_s\}\). Suppose a map
\[
          g:V(J)\setminus D\longrightarrow V(J)\setminus S
\]
preserves every adjacency value, with diagonal value zero, so that
nonadjacent vertices may have the same image. Then
\(s\le(b-1)|D|\).
\end{lemma}

\begin{proof}
If both vertices of \(C_i\) can be iterated \(t\) steps and
\(g^t(v)=g^t(p)\) for \(p\in C_i\), then \(v=p\). Indeed, a distinct
\(v\) would miss \(p\) and see its twin by preservation of the two
adjacency values, an impossibility.

Each pair has a first time \(t_i\ge0\) at which a member \(p_i\)
reaches \(D\). Otherwise the infinite orbit of \(x_i\) repeats,
and cancelling the common iterates by the observation gives \(x_i\)
in the image of \(g\). Among pairs with the same first hit vertex
in \(D\), all times are distinct. Order these as \(t_1<\cdots<t_k\).
The same cancellation gives
\[
                 g^{t_j-t_{j-1}}(p_j)=p_{j-1}\qquad (2\le j\le k).
\]
Start with the clique \(C_k\). At step \(j\) we have a clique containing
\(p_j\) whose members can all be iterated \(t_j\) steps. Advance by
\(t_j-t_{j-1}\) steps. The new clique has the same size, contains
\(p_{j-1}\) and misses \(x_{j-1}\) since the number of steps was
positive. Hence \(x_{j-1}\) is the other twin and can be added.
All members can still advance \(t_{j-1}\) steps. The final clique has
size \(k+1\), so each hit vertex accounts for at most \(b-1\) pairs.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:projection}]
Replace every variable vertex by $\ell$ copies, keeping the edges
between groups constant on copies of each pair and keeping each
group a clique. Write $M=m\ell$. We will take $\ell$ arbitrarily
large after $t,m$ are fixed.

\paragraph{The ranges.}
For each test form an ordinary \emph{range} consisting of its groups
together with new private blocks, one for each private position.
A private block is a clique with a set of $M$ vertices for each
member of the corresponding true class. Wire the blocks to each
other and to the groups of the test according to $F$.

For each variable group make one additional \emph{protection range}
using just this group and new private vertices. Assign an independent
set $S$ of $s\ge2$ vertices of $H$ to the group. For each vertex of
$H-S$ use a private set of size $M$, with adjacencies between sets
as in $H-S$. We require that for every ordered $s$-tuple of distinct
members of the group, each set has at least $cM$ candidates with the
prescribed adjacencies to this tuple, where $c=2^{-s-1}$.

If $H$ has false twins, take such a pair as $S$. They are singleton
true classes. Use their common relations to the other vertices and
combine the sets belonging to each remaining true class into one
clique block, just as in ordinary ranges. Otherwise we will specify
$S$ and the internal signs below, using one block per set. Independent
fair edges to the protected group give the candidate condition with
positive probability by a binomial tail bound over $O_H(M^s)$ tuples.
Each range has its own private blocks. Groups may be shared. All
remaining pairs between private blocks of different ranges or from a
private block to a group outside its range are set independently
complete with probability $p\in[1/3,2/3]$, empty otherwise, with
one choice per pair of blocks or block and group.

\paragraph{Concentration in one range.}
In any induced $H$ at most $ab$ vertices are in groups. Every private
block has at most $B=2^b$ occupants. Indeed this holds for cliques,
and an independent block occurs only in a protection range when $H$
has no false twins. Its occupants can be distinguished only by the
at most $b$ vertices in its group.

Fix $L=\lceil C_{a,b}\ln h\rceil$ with $C_{a,b}$ sufficiently large.
With probability tending to one as $h$ grows, every induced $H$
has at least $h-L$ vertices in private blocks of one range.
Otherwise, among the $v\ge h-ab$ private vertices, each range has
at most $v-L/2$ vertices, so at least $vL/4$ unordered pairs cross
between ranges. They impose at least $vL/(4B^2)$ independent random
constraints. A union bound gives at most
\[
    (3a(h+1))^h(2/3)^{(h-ab)L/(4B^2)}=o(1)
\]
over assignments to blocks or groups. These bounds are uniform in
$S$, the group sizes and $p$.

\paragraph{Excluding a protection range when there are no false twins.}
In this case we now choose $S$ to ensure that the range with
at least $h-L$ private occupants cannot be a protection range.
Put $k=(b-1)(b+1)L$.

First suppose some $D\subseteq V(H)$ with $|D|\le L$ is such that
$J=H-D$ has more than $k$ pairwise anticomplete nonsingleton true
classes. Take a pair in each of these classes, choosing one member
of each pair for $S$. In every protection range make the blocks
indexed by $D$ cliques and all others independent. If at least
$h-L$ vertices of a copy lie in the private blocks there, restrict
the source to $J$ and discard the at most $L$ vertices outside
these blocks and the at most $bL$ vertices landing in blocks
indexed by $D$. Reading block indices gives a map of the remaining
vertices into $J-S$ preserving both adjacency values, with diagonal
zero. Lemma~\ref{prot:orbit} gives $s\le k$, a contradiction.

Otherwise, for every such $D$ at most
$W=bR(b+1,k+1)=O_b(L^b)$ vertices of $H-D$ have a true twin in
$H-D$. Indeed take one representative per nonsingleton class and
use the Ramsey bound $R(i,j)\le\binom{i+j-2}{i-1}$. The same bound
gives an independent set $S$ in $H$ of size $W+L+1$ for large $h$.
Use clique blocks throughout. If at least $h-L$ vertices land in
the private blocks of this protection range, delete the other
vertices in the source. Any two occupants of a block are then true
twins, so at least $h-L-W$ distinct blocks are needed. Only $h-s$
are available.

\paragraph{Excluding all outsiders.}
The remaining possible main ranges are ordinary ranges and, when
$H$ has false twins, protection ranges for a false pair. Each has
one clique block for all but at most $a$ positions of $F$, and
each block has constant relations to every vertex outside it.
Suppose a copy has a vertex outside its main range. Take a transversal
of the source true classes containing that vertex. The transversal
induces $F$ and uses each private block of the main range at most
once since $F$ has no true twins. We thus have sets $X,Y\subseteq V(F)$
of size at least $u-L$ inducing isomorphic graphs, where $X$ indexes
the transversal vertices in those blocks and $Y$ their positions.
An outside block or group $w$ containing the chosen vertex $v$ of
the transversal has independent random bits to those blocks.

If $F$ has at least $\lceil100L\ln u\rceil$ degree values pairwise
more than $L$ apart, take $p=1/2$. Then $F[Y]$ still has at least
$90L\ln u$ distinct degrees, since at most $L$ representatives were
lost and degrees drop by at most $L$. For each degree class in
$F[Y]$, the number of neighbours of $w$ must match the count for
$v$ in the corresponding class of $F[X]$. Each requirement has
probability at most $2/3$ by leaving one bit unexposed, independently
between classes. The union bound over the range, $X,Y,w,v$ is at most
\[
     u^{2L+O_{a,b}(1)}(2/3)^{90L\ln u}=o(1).
\]
Otherwise take a maximal such separated set of values. Choose $p$
so that $pu$ is at distance greater than $3\sqrt{u\ln u}+3L$ from
all these values, possible since the excluded length is $o(u)$.
By Hoeffding's inequality, simultaneously for all $O_{a,b}(u)$
choices of range and outsider, with high probability the number
of neighbouring private blocks differs from $pu$ by at most
$2\sqrt{u\ln u}+a$. This count and the degree of $v$ in the transversal each equal
the count on $Y$ plus between zero and $L$, so differ by at most $L$. Every degree in $F$ lies within $L$
of the separated set, a contradiction.

Fix choices achieving these exclusions and concentration. A copy
confined to a protection range for false twins is impossible since
its transversal could use at most one vertex in each of $u-2$ private
blocks and at most one in the single group, all of which are cliques
with constant external relations inside the range. In an ordinary
range any transversal gives a projection on forgetting copy indices.
Indeed two copies of the same variable vertex would be true twins
in the transversal. Hence every original induced $H$ contains a
certificate. There are only $M^2 2^{-L_t}$ pairs forming certificates,
so for our host of order $N$, where $M\le N\le C_H M$ for a constant
independent of $t$, the induced density is at most $2^{-L_t}$.

\paragraph{Completing a copy after edits.}
Allow $\lambda M^2/t$ edits and call a physical vertex good if it is
incident with at most $\rho M$ of them. Here $\rho>0$ and then
$\lambda>0$ are sufficiently small constants independent of $t$.
Suppose good vertices already realize all marked classes of an
ordinary range or the prescribed independent set of a protection
range. Complete them by independent uniform choices from the private
candidate sets for all remaining vertices. Each pair involving a
fixed good vertex is spoiled with probability at most $\rho/c$,
and each pair of chosen representatives with probability at most
$\lambda/(tc^2)$. Take both bounds below $1/h^2$. A union bound
gives an induced $H$. Thus, if there is no such copy, the good
members of each group contain no independent $s$-set. Any
$P=R(h,h)$ of them contain an $h$-clique.

Independently sample one physical copy per base variable vertex.
Make the sampled intergroup edits in the base system, leaving
intragroup pairs unchanged. Also join every vertex whose sample
is not good to all of $m$ auxiliary vertices originally isolated.
The expected number of edits is at most $(1+2/\rho)\lambda m^2/t$,
since at most $2\lambda M/(\rho t)$ physical vertices are not good.
Choose $\lambda$ so this is at most $\zeta m^2/(4t)$. With probability
at least $3/4$, stability gives a violation on good samples, since
the auxiliary edits exclude any other sample. Thus some fixed
test and base tuple of length $j\le a$ give a violation on good
samples with probability at least $\eta=1/(4am^a)$.

Sample $P$ times with replacement at each of these $j$ coordinates.
With probability at least $\eta^{P^j}$ every transversal succeeds.
Indeed, duplicating a coordinate to $P$ independent choices raises
the conditional success probability to its $P$th power, so by
Jensen's inequality the new probability is at least the $P$th
power of the old one. Do this one coordinate at a time. Taking
$\ell>2(aP)^2/\eta^{P^a}$ ensures positive probability of success
without any collisions. We may now take a clique of the required
size at each mark. All cross relations are correct, so private
completion gives the desired contradiction.

Take $t=\lfloor\lambda/(2C_H^2\epsilon)\rfloor$. The host is at
least $\epsilon N^2$ edits from induced $H$-freeness, giving
$L_H(\epsilon)=\Omega_H(1/\epsilon)$. Theorem~\ref{thm:upper}
supplies the other inequality.
\end{proof}

\section{Tests on two independent sets}\label{pkt:section}

\begin{lemma}\label{pkt:main}
Let \(F\) range over a sequence of graphs without true twins, with
\(\omega(F)\le b\) for a fixed integer \(b\). Suppose there are disjoint
independent sets \(I,J\) in each graph with
\[
                 |\{N_F(x)\cap J:x\in I\}|\longrightarrow\infty.
\]
On a subsequence we can fix integers \(D\ge1,k\ge0\) and use the
systems of Lemma~\ref{rule:D} with all variable groups made cliques,
either toggling all pairs across the sides or making no toggle.
For each test we can assign its groups to distinct marked vertices
of \(F\) inducing the pattern of a violation, so that every projection
contains a certificate. The same lists of vertices can be used
for all systems with these parameters, taking sublists appropriate
to each test.
\end{lemma}

The group bound \(a(D,k)\) may far exceed both \(D\) and \(k\).
We use successive projections, each time taking the source as the
next target. We retain cliques of occupants and give them an integer
score and a cost computed from vertex degrees. A projection without
a certificate will increase the score or, at equal score, decrease
the cost. We first explain how to limit the length of such decreases
independently of the degrees.

\subsection{Choosing indices}

Fix \(m\). A state has at most \(m\) entries at distinct rational
indices, called outer indices. Each entry has a counter in
\(\{0,\ldots,m\}\) and at most \(m\) distinct rational inner indices,
ordered only within that entry. Each listed index, outer or inner,
carries a pair of integer coefficients of absolute value at most
\(m\). The type records all data up to increasing relabelling of the
outer indices and independent increasing relabellings within the
entries. Write \(N\) for the number of types, including the empty one.

\begin{lemma}\label{pkt:order}
Suppose a total preorder on states compares two states using only
their types, the joint order with coincidences of the outer indices,
and the analogous inner orders at common outer indices.
At each step a first player gives a nonempty open interval. A second
player must move to a strictly smaller state, introducing new outer
indices only in this interval. Old entries can disappear, remain
unchanged, or change with a strict decrease of their counter.
The first player can prevent \(N+1\) consecutive moves from any
initial state.
\end{lemma}
\begin{proof}
Starting with all states, repeatedly retain those currently present
from which every interval admits a legal move to a currently present
state. By order invariance each set is a union of types, so there
are at most \(N\) strict reductions. A state removed at step \(j\)
cannot survive \(j\) moves against optimal interval choices.
We exclude a nonempty stable family \(\mathcal S\) by induction
on the bound on the number of entries, the zero case being immediate.
The same argument allows any subset of types.

There is no minimum in \(\mathcal S\). Call a type coinitial if below
each state in \(\mathcal S\) there is a strictly smaller state of that
type in \(\mathcal S\). Take \(A_0\in\mathcal S\) strictly below one
lower bound in \(\mathcal S\) for each non-coinitial type. Every state
at or below \(A_0\) in the family has coinitial type.

Fix a coinitial type \(U\). Its outer support is nonempty. Two
\(U\)-states with separated supports cannot be equivalent, as then
all \(U\)-states would be equivalent by comparison with a third to
their right. Reverse the outer order if necessary so the left state
is smaller.

Let \(A\) have coinitial type. A \(U\)-state wholly to its left
is strictly smaller. Indeed place a \(U\)-state to the left of
both \(A\) and some \(U\)-state strictly below \(A\), then use
order invariance. A \(U\)-state wholly to its right is strictly
larger, by placing one to the right of a \(U\)-state and a strictly
smaller state of the type of \(A\). In each open gap of the support
of \(A\), all \(U\)-states contained there compare the same way with
\(A\). Equivalence is impossible since two separated supports fit
in the gap. Thus the comparison changes from smaller to larger at
one index \(p(A)\) of \(A\). For coinitial types,
\(B\preceq A\) implies \(p(B)\le p(A)\), by placing a \(U\)-state
between the two indices in a gap of the combined supports if the
inequality fails.

Allow intervals only in a ray strictly to the right of \(A_0\).
Consider family members at or below \(A_0\) with outside indices
drawn from the support of \(A_0\). They still admit replies within
this subfamily. Each has at least one outside entry by the inequality
for \(p\). Minimize the sum of one plus the counter over the outside
entries and fix those exact entries of a minimizer. No reply can now
delete or change any of them. The remaining states on the ray form
a union of types, since comparison with \(A_0\) uses only their type
and the fixed data. The ray has the order of the rationals and at
least one fewer entry is available, contradicting induction.
\end{proof}

\paragraph{Finite lists.}
Each index will have two real weights, and we compare states by
total cost, the sum of weights times their coefficients. For \(R\)
rounds we need at most \(q\) fresh outer indices in each offered
interval, allowing also \(q\) losses anywhere per round. We may use
an inner list as well, selecting at most \(r\) fresh indices per new
entry at its creation and allowing \(r\) further losses per round.
The selected batch is available for later changes to that entry.
We may restart the strategy after any round. The necessary initial
outer length depends only on \(m,R,q\), even if \(r\) is specified
later.

Shrink each proposed interval to lie in a gap between previously
offered indices, allowing also the two end gaps.
Keep the identifications of these indices with rationals through
all restarts. To leave \(h\) unused indices per gap after a round
it suffices to start with \((q+1)(h+q)+q\) per gap. Place \(q\)
indices leaving \(h+q\) in each new gap, including end gaps. Work
back from \(h=1\) to obtain a required length \(n_0\ge3m\), enlarging
it as necessary.

For a fixed initial outer length \(n_1\), apply finite Ramsey to
the inner list for subsets of each size up to \(2m^2\), recording
all comparisons on those indices in relative order with the outer
indices named. Keep \(n_1(3m^2+3Rr+3)\) homogeneous indices.
Now apply Ramsey to the outer list for sizes up to \(2m\), recording
all comparisons in relative order with at most \(2m^2\) abstract
ordered inner indices. The latter number of colours depends only on
\(m\), so \(n_1\) sufficient to obtain \(n_0\) outer indices can be
chosen before \(r\). Give these outer indices disjoint successive
segments of the inner list of length \(3m^2+3Rr+3\), embedding each
selected batch in its own rational order. This determines all
inner comparisons between entries by outer order. The resulting table
gives a total preorder as in Lemma~\ref{pkt:order}, since any three
states can be realized together. Without inner indices simply omit
the inner step and use types with no inner indices.

\subsection{Choosing the marked vertices}

We prove Lemma~\ref{pkt:main}. Pass to a subsequence with patterns
of increasing length between \(x_i\in I\) and \(y_j\in J\) given by
one of
\[
                      [i\le j],\qquad [i=j],\qquad [i\ne j].
\]
Indeed, start with distinct rows. Repeatedly choose a column \(y_i\)
splitting the remaining rows, take \(x_i\) from a smaller part and
continue on a larger part. The columns are distinct and entries
below the diagonal are opposite to the diagonal in their column.
Make the diagonal constant by restriction and the upper triangle
constant by Ramsey. A strict half-graph gives the first pattern by
reversing both orders and shifting one list by one.

For the first two patterns use \(P=F\) without a toggle. For the
third use \(P=\bar F\) and toggle only across the sides. All degrees
and edge counts below are in \(P\). Only cross pairs are toggled in
the tests. We thus have a half-graph or
a matching across the sides. For a positive test with conclusion
across the sides, choose marks independent on each side in \(F\),
with exactly one cross edge in \(P\), the conclusion. For the
negative test and binary tests within one side use any pair with
the required adjacency. Both values occur.

The negative and same-side binary tests admit no projection. Their groups have constant
adjacency opposite to the prescribed one, so two occupants of one
mark would be true twins in \(F\). Single occupancy everywhere
would change the edge total by one. For a positive test across the
sides let \(E\) count cross edges in \(P\) between occupants of
marks. The same argument excludes \(E=0\). If \(1\le E\le D\),
keep the two endpoints of one such edge and one representative
of each other nonempty group. After undoing the toggle their maximum
degree is at most \(D\). By Lemma~\ref{rule:D} a certificate follows
unless more than \(k\) groups are empty, even allowing omissions from
the conclusion pair.

Suppose the lemma fails. Thus for any fixed \(D,k\), eventually
every choice of lists serving all tests of size at most \(a(D,k)\)
admits some such positive test and a projection with
\begin{equation}\label{pkt:bad}
            E>D \quad\text{or more than \(k\) empty marks}.
\end{equation}
We allow the test and system to depend on the lists. We shall choose
lists repeatedly on a single sufficiently late graph. These lists may use
any vertices of \(F\).

\paragraph{Packets.}
A packet is a nonempty clique in \(F\) assigned to side \(0\) or
\(1\). Packets are disjoint and different packets on the same side
are anticomplete in \(F\). Thus when \(P=\bar F\), packets are
independent in \(P\) and different packets on the same side are
complete to one another in \(P\). Initially all other vertices form a common
excluded set, never marked in these rounds. A configuration is attainable
if it occurs arbitrarily late along the sequence.

In the half-graph case maximize \(c_0+c_1\) so that for every length
it is attainable to have pairs of packets, of sizes \(c_0,c_1\)
on the respective sides, with cross adjacencies \([i\le j]\)
between the left packet at \(i\) and the right packet at \(j\).
The initial singletons suffice and \(c_i\le b\). Fix \(m_0\) such
that eventually neither size can increase by one with the other
fixed at length \(m_0\).

In a round use both packets at a fresh index as the main pair for
the conclusion, with left packets at later fresh indices and right
packets at earlier fresh indices as auxiliaries. In each used packet
mark one vertex of maximum current degree. The resulting lists
work for every test by taking the requisite numbers of auxiliaries.
Retire the offered indices and keep an intact index in every gap,
as arranged above. For common notation set
\[
             p_i=c_i,\qquad \alpha_i=\lambda=L=K_1=0.
\]

\paragraph{Matching parameters.}
Here a unit consists of one packet or a pair on opposite sides
joined by some edge in \(P\). Across sides there are no edges of
\(P\) between different units. A one-packet unit is an auxiliary.
A spare is a two-packet unit of singletons. Maximize \(c_0+c_1\) so that for
every \(s\) it is attainable to have \(s\) auxiliaries of size
\(c_i\) on each side \(i\) and \(s\) spares simultaneously. Split
the original matching into three lists to start with \(c_0=c_1=1\).
Fix \(m_0\) such that eventually neither size can increase by one
with \(m_0\) units of each kind and the other size fixed.

In addition allow main units with packet sizes \(1\le p_i\le c_i\)
and a designated cross edge. Put
\[
                    \alpha_i=c_i-p_i,\qquad
                    \lambda=\alpha_0+\alpha_1.
\]
For a main unit let \(w_i\) be its maximum degree on side \(i\),
always measured in the whole graph \(P\). Write \(w(B)\) for the
maximum degree in auxiliary \(B\). Choose \(e\in\{0,1\}\) and
\(T_0,T_1\subseteq\{0,1\}\). With tolerance \(L\ge0\) require in
each main unit that the designated endpoint on side \(i\) has
degree at least \(w_i-L\) and that
\[
   w_e\ge w_{1-e}-L,\qquad w_i\ge w(B)-L
        \quad\text{for all auxiliaries \(B\) on sides in \(T_i\)}.
\]
A tuple \((p_0,p_1,e,T_0,T_1)\) is feasible if for each \(n\)
there is a tolerance \(L=L(n)\) such that for every \(s\) it is
attainable to have \(n\) main units and \(s\) of each earlier kind.
Extra spares with a common choice of \(e\) and empty \(T_i\) suffice
initially. Maximize lexicographically
\begin{equation}\label{pkt:opt}
       (p_0+p_1,\ \alpha_0|T_0|+\alpha_1|T_1|,\ \alpha_e)
\end{equation}
among feasible tuples. Fix \(m_1\) such that for each tolerance
\(L'\) there exists \(m'\) for which eventually no strict improvement
has \(m_1\) main units and \(m'\) of each other kind at tolerance
\(L'\). This follows by negating feasibility and taking maxima
over at most \(32b^2\) tuples, since surplus units can be dropped.
Put \(K_1=32b^2m_1\).

On each side split the auxiliaries into high and low lists, with
every high initial maximum degree at least every low one. In each
round take one fresh main unit and mark both designated endpoints.
For all other marks use fresh high auxiliaries, marking a vertex
of maximum current degree in each. Reserve the low lists and the
spares for testing maximality.

\subsection{Successive projections}

We give the common argument for both patterns, specifying the order
of all choices at the end. For \(R\) rounds with size bounds
\(a_\ell\) put
\[
       J_\ell=\sum_{j<\ell}ba_j,\qquad J_*=\sum_{j=1}^R ba_j.
\]
In round \(\ell\) choose a projection \(g\) as in~\eqref{pkt:bad}
and pass to its source copy of \(F\). There are at most \(ba_\ell\)
occupants of marks, since each marked fibre is a clique in \(F\).
The number of empty positions and the degree difference between
any vertex and its image are also at most \(ba_\ell\). Indeed the
occupied private positions correspond bijectively to their occupants
and all relations incident with them are preserved.

\paragraph{Records.}
For each packet actually marked take as its record the occupants
of \emph{all} its positions, including the private ones. Each record
is still a clique in \(F\), possibly empty. The records of one
round form a block. All earlier records and excluded vertices
continue through their occupied private positions alone. Keep in
reserve only unused intact units, or intact pairs of packets at
unoffered indices in the half-graph. Add all remaining vertices to
the excluded set.

Same-side anticompleteness in \(F\) persists. In \(P\), unused
packets keep all their prescribed cross relations to other unused
packets and to records. In the matching case records of different
blocks have no cross edges. In particular any outside vertex
distinguishing members of an unused packet lies in the excluded
set or in its opposite packet in the same matching unit. These
facts follow inductively since unused packets and old records
are private. Two surviving occupants of one mark can only be
distinguished by surviving occupants of opposite marks of that
round. They agreed at birth on all private positions and all
later preimages preserve this agreement. Hence a record larger
than its original packet is incident with a \emph{surviving edge},
a cross edge of \(P\) between surviving occupants of marks of its
block. Indeed it contains two occupants of its mark, and they
cannot be true twins in \(F\).

For a record \(A\) on side \(i\) let \(c_A=c_i\), let \(h_A\) be
its original packet size (\(p_i\) for a main packet, \(c_i\)
otherwise), let \(w_A\) be the initial maximum degree in that packet
and \(n_A\) its current size. Before round \(\ell\) every member
has degree at most \(w_A+J_\ell\) by tracing its successive images
back to the initial graph. An intact packet has maximum within
\(J_\ell\) of its initial value. Any surviving occupant of a mark
has degree at least \(w_A-L-3J_*\), since the vertex marked was
originally within \(L+2J_*\) of the maximum.

\paragraph{Score.}
With \(x_+=\max(x,0)\), put in each block
\[
     \xi=\sum_A(n_A-c_A)_+,\qquad d_A=(c_A-n_A)_+,\qquad
     d_*=\sum_A d_A,\qquad t=\xi+(\lambda-d_*)_+.
\]
Each block has \(\sum_A(c_A-h_A)=\lambda\), since only its main
pair can have smaller packets. The score \(S\) is the sum of \(t\)
over blocks. At birth of a block the number \(z\) of empty positions
outside the used packets satisfies
\begin{equation}\label{pkt:vacancy}
             z=\sum_A(n_A-h_A)=\xi+\lambda-d_*\le t
\end{equation}
by conservation of the vertex count. Each loss from an old block
decreases its contribution by at most one, so \(S\) never decreases.
At unchanged score \(d_*\le\lambda\) in the new block, and each
outside loss is from an old block and costs one unit of score.
In particular every previously excluded vertex survives.

At every stage
\begin{equation}\label{pkt:excess}
                       \sum_{\text{blocks}}\xi\le K_0=2bm_0 .
\end{equation}
Otherwise on some side \(i\) we have \(m_0\) records with more than
\(c_i\) members. Keep \(c_i+1\) members in each. In the matching
case these serve as auxiliaries together with intact low auxiliaries
on the other side and spares. In the half-graph pair each chosen
left record with an intact right packet in the gap immediately
after its index, or each chosen right record with an intact left
packet in the gap immediately before. These configurations contradict
the choice of \(m_0\). By~\eqref{pkt:vacancy} even a score increase
therefore loses at most \(K_0+\lambda\) outside positions, a bound
independent of the sizes of the tests.

\paragraph{Blocks requiring signed costs.}
Define \(W=\sum_A(c_A-h_A-d_A)w_A\) in a block. Call the block
signed if
\begin{equation}\label{pkt:signed}
       d_*<\lambda\quad\text{or}\quad
       (d_*=\lambda\ \text{and}\ W<-\lambda L).
\end{equation}
We claim there are at most \(K_1\) signed blocks. This is immediate
for the half-graph as \(\lambda=0\) and \(h_A=c_A\).

In a signed matching block some \(n_A>h_A\), since otherwise
\(d_A\ge c_A-h_A\) for all \(A\), with equality throughout if
\(d_*=\lambda\). Thus there is a surviving edge. In its incident
records \(B_0,B_1\) take \(\min(c_i,n_{B_i})\) members on each
side, including the endpoints, to form a proposed main unit with
that edge designated. Distinct blocks give compatible units, also
compatible with the intact low auxiliaries and spares. By the degree
bounds above all comparisons below between initial weights allowing
a loss of \(L\) hold for these proposed units and low auxiliaries
with tolerance
\[
                         L'=4L+10J_*+1.
\]
Indeed the new maxima and designated endpoints are between
\(w_{B_i}-L-3J_*\) and \(w_{B_i}+J_*\).

If some surviving edge has \(d_{B_0}+d_{B_1}<\lambda\), it improves
the first entry of~\eqref{pkt:opt}, as the proposed size is
\(c_0+c_1-d_{B_0}-d_{B_1}\). Use empty new sets \(T_i'\)
and choose \(e'\) by the larger new maximum. Otherwise
\(d_*=\lambda\), \(W<-\lambda L\), and every positive deficit
occurs on the two incident records of every surviving edge.
Write \(A_i\) for the original main record on side \(i\).
If \(\alpha_i>0\) and \(d_{B_i}>0\), then \(B_i=A_i\).
Indeed otherwise \(A_i\) has grown to at least \(c_i>p_i\), forcing
a surviving edge missing that deficit.

If the total deficit on each side were \(\alpha_i\), this would
give \(W=0\). Thus the deficit has increased by \(r\ge1\) on some
side \(i\) and decreased by \(r\) on the other side \(j\). As
\(A_j\) has grown, choose a surviving edge through \(B_j=A_j\).
Since \(r\le\lambda\), we have
\[
                  W=r(w_{A_j}-w_{B_i})<-\lambda L,\qquad
                  w_{B_i}>w_{A_j}+L.
\]
Take \(e'=i\), \(T_j'=T_j\). The comparisons with low auxiliaries
on sides in \(T_j\) hold for both new packets.

If \(B_i=A_i\), the strict inequality forces \(e=i\). Take
\(T_i'=T_i\cup T_j\). With new deficits
\(\alpha_i+r,\alpha_j-r\) the second entry of~\eqref{pkt:opt}
cannot decrease, and the third increases. Otherwise \(B_i\) was a
high auxiliary, \(\alpha_i=0\), and \(i\notin T_j\) since the
comparison for \(A_j\) would have included \(B_i\). Take
\(T_i'=T_j\cup\{i\}\), using the ordering of high and low
auxiliaries. The second entry increases by \(r\).

Thus more than \(K_1\) signed blocks would supply \(m_1\) main units
of a single improved tuple, impossible with \(m'\) remaining low
auxiliaries on each side and \(m'\) spares for the tolerance \(L'\).
This proves the claim and yields
\[
                      S\le K=K_0+\lambda K_1 .
\]

\subsection{Rounds of unchanged score}

Give a signed block cost
\[
               \sum_A(n_A-h_A)w_A=\sum_A(n_A-c_A)_+w_A+W
\]
and every other block just the first sum on the right. Let \(C\)
be the total cost. Consider a round of unchanged score, and let
\(Z\) be the \(z\le K\) empty positions outside the used packets.
For \(v\in Z\) let \(A(v)\) be its old record. We have
\begin{equation}\label{pkt:cost}
   \Delta C\le\sum_{\text{new}}(n_A-h_A)w_A-\sum_{v\in Z}w_{A(v)}
                          +(K+1)\lambda L.
\end{equation}
Indeed remove the losses in any order, each reducing its old
block's score by one. In a signed block removal from \(A\)
subtracts \(w_A\) before a possible switch of formula. Such a
switch must be at \(d_*=\lambda\) with \(W\ge-\lambda L\), since
increasing \(d_*\) past \(\lambda\) would leave that block's \(t\) unchanged.
Thus it adds at most \(\lambda L\). In an unsigned block a removal
reducing the score has \(n_A>c_A\) before removal, leaving all
deficits unchanged and subtracting \(w_A\). Finally the new block
has \(d_*\le\lambda\), so its cost exceeds the signed expression
by at most \(\lambda L\).

\paragraph{Edge count.}
In the new block let
\[
       d=\sum_A(h_A-n_A)_+\le d_*\le\lambda,\qquad
       f=\sum_A(n_A-h_A)_+=d+z\le K+\lambda .
\]
For \(B=K+2\lambda+2b+2\) put \(M_\ell=10B^2(1+L+J_\ell)\).
We show
\begin{equation}\label{pkt:edges}
              E\le\sum_{v\in Z}w_{A(v)}
                    -\sum_{\text{new}}(n_A-h_A)w_A+M_\ell .
\end{equation}
Delete \(Z\) from the target and delete \((h_A-n_A)_+\) empty
positions in each newly used packet. There are enough since the
number of occupied positions there is at most \(n_A\). Each deletion
costs at most the corresponding weight plus \(J_\ell\). Ignore all
cross edges between used packets, initially at most \(b^2\), all
between the two main packets.

Place one occupant at each retained position, keeping all occupants
of private positions and filling any remaining holes with occupants
of the mark in the same packet. If the mark was empty, all holes
there have already been deleted. This restores \(\min(n_A,h_A)\)
members per packet, with adjacencies unchanged within each packet
and between packets on the same side. For an auxiliary, replacements
can differ elsewhere only towards previously excluded vertices,
all still present. The mark maximized current degree and hence
these replacements cost no edges. In a main packet the mark was
within \(L+2J_\ell\) of the current maximum. Allow another \(b\)
for discrepancies towards the opposite main packet whose edges
are ignored. There are at most \(2b\) main replacements.

Insert the \(f\) remaining occupants of marks. Each from packet
\(A\) contributes at least
\[
                        w_A-L-J_\ell-z-d-b
\]
edges to retained vertices. Indeed the mark had current degree
at least \(w_A-L-J_\ell\), at most \(z+d\) positions were deleted
and it had at most \(b\) neighbours among used packets across the
sides. On its own side count one occupant per retained position.
Inside its packet it sees all retained members in \(P=F\), and
had no such neighbours originally in \(P=\bar F\). Restoring the
ignored pairs adds at least \(E\) edges. Comparing the equal edge
totals proves~\eqref{pkt:edges}, as the accumulated error is at most
\[
     (z+d)J_\ell+b^2+2b(L+2J_\ell+b)
             +f(L+J_\ell+z+d+b)\le M_\ell.
\]
In particular this error is independent of the number of auxiliaries
used in the round.

Choose recursively
\begin{equation}\label{pkt:choice}
          k=\lambda,\qquad D_\ell=\lceil1+M_\ell+(K+1)\lambda L\rceil,
                    \qquad a_\ell=a(D_\ell,k).
\end{equation}
An empty mark leaves at most \(h_A-1\) occupants in its packet and so costs at least one unit of \(d\), so there are at
most \(k\) empty marks. Thus \(E>D_\ell\) by~\eqref{pkt:bad},
and~\eqref{pkt:cost} and~\eqref{pkt:edges} give \(\Delta C<0\).

\subsection{Termination}

Represent \(C\) by a state of Lemma~\ref{pkt:order}. In the
half-graph the outer indices are the original indices of the pattern,
each with its two initial packet weights. Use coefficients
\((n_A-c_A)_+\), zero for absent records, with their sum at that
index as counter. Drop indices of counter zero. There are no inner
indices. At unchanged score every old index whose data change
disappears or has its counter decreased.

In the matching case give each block one entry if it is signed or
\(\xi>0\), using its main unit as outer index with counter \(t\).
Pair the two lists of high auxiliaries arbitrarily to make inner
indices. Each index carries its two initial packet weights. Use
the coefficients in the cost formula and list only inner indices
with some nonzero coefficient. There are at most \(K_0+K_1\)
listed blocks, each with sum of absolute coefficients at most
\(K_0+2\lambda\), since signed blocks have \(d_*\le\lambda\).
At unchanged score an unlisted block has counter zero and cannot
reappear, and every retained old block with changed data decreases
its counter.

Thus take \(m=K+K_0+K_1+2\lambda+2b+5\), let \(N\) be the
corresponding type count and set \(R=(K+1)(N+1)+K\).
For the half-graph use \(L=0\) in~\eqref{pkt:choice} and take
a sufficiently long list by the finite selection argument with
\(q=(b+2)\max_\ell a_\ell\), covering both offers and losses.

For matchings use one fresh outer index per round, with
\(q=K_0+\lambda+1\) sufficient by~\eqref{pkt:vacancy}
and~\eqref{pkt:excess}. This gives the required number \(n_1\)
of main units before the inner list size is known. Now take
\(L=L(n_1)\), then~\eqref{pkt:choice}, then \(J_*,L'\) and the
corresponding \(m'\). Reserve \(\max(m_0,m')+J_*\) low auxiliaries
on each side and as many spares. Take enough high auxiliary pairs
for the finite selection argument with \(r=(b+2)\max_\ell a_\ell\).
This covers the number offered and all further losses, as each
lost unit requires at least one empty position. The two packets
in a high pair are separate units and can be used independently.

In either case choose a graph with the required initial configuration
sufficiently late for the finitely many maximality exclusions and
the assumed availability of projections. Choose fresh outer indices
according to the first player's strategy, restarting it after each
score increase. At unchanged score the move is legal by the strict
cost decrease and the counter condition. There are at most \(K\)
score increases, and every run of unchanged score lasts at most
\(N\) rounds. This rules out \(R\) rounds and proves
Lemma~\ref{pkt:main}. \hfill\(\square\)

\section{Completion of the linear lower bound}\label{sec:finish}

\begin{proof}[Proof of Theorem~\ref{thm}]
Fix $b=r-1$ and suppose there is a sequence of counterexamples $H$
of increasing order. Their graphs $F$ of true classes are connected,
have no true twins, have clique number at most $b$ and tend to infinity
in order. We always pass to subsequences before choosing the depth
$t$ of a system.

If the number of distinct open neighbourhoods in $F$ is unbounded,
we may assume it tends to infinity. Choose one representative per
neighbourhood and by Ramsey's theorem take an independent subset $I$
of size tending to infinity. Its rows in the adjacency matrix are
distinguished outside $I$, so there are at least $\log_2|I|$ distinct
columns there on $I$. Taking one vertex per such column and applying
Ramsey again gives a disjoint independent set $J$ of size tending to
infinity with distinct neighbourhoods in $I$. Interchanging $I,J$,
Lemma~\ref{pkt:main} gives the marks and systems of
Lemma~\ref{lem:projection} with a uniform bound on the numbers of
groups and tests. This contradicts the choice of $H$.

We can therefore assume that the number of classes of equal open
neighbourhoods is fixed. Pass to a subsequence where each class has
bounded size or size tending to infinity, calling the latter classes
large. Choose a large class $U$ and a neighbour $x$ of $U$, taking
$x$ in a large class if possible. Use Lemma~\ref{rule:S}. In every
test mark $x$ as centre and distinct vertices of $U$ as leaves.

Fix a projection $g$ for such a test. At most $ba_\star$ vertices
land on marks, so at most this many private positions are empty.
In each large target class the occupants of the used private positions
are false twins in the source, since their adjacencies to every other
vertex are prescribed. They belong to a single large source class.
Every large source class occurs in this way since only boundedly
many vertices can land on marks or in small classes. Thus we have
a bijection between the large classes in source and target.

Partition $V(F)$ into cells by the vector of adjacencies to the
large classes, using zero on one's own class. Comparing a vertex
with a private occupant in each matched pair of classes shows that
$g$ sends each cell into the cell given by the corresponding
coordinate permutation $\sigma$. We may always use an occupant
different from the vertex being compared. We view $\sigma$ as
acting on all binary vectors, allowing empty cells. The cell $X$
of $x$ and cell $Y$ of the leaves differ in the $U$ coordinate.
An independent set within any cell maps injectively to an
independent set in the next cell. Indeed every fibre is a clique,
and a new edge between two distinct marks could only join $X$
and $Y$.

We claim that $x$ is periodic under $g$. When $x$ belongs to a
large class, it is isolated in $F[X]$, by the coordinate of that
class. The independence numbers along the cycle of $X$ under
$\sigma$ are nondecreasing and hence equal. Starting with a maximum
independent set of $X$ and iterating $g$, we obtain maximum
independent sets, each mapped bijectively to the next. Every return
to $X$ includes $x$. The sets eventually repeat at returns, so some
positive power of $g$ permutes a set containing $x$. Otherwise
$U$ has no large neighbour. Then $Y$ has the zero vector, and the
orbit of $x$ never meets any leaf mark. If its first repetition
were at a private position, two different preimages would occupy
that position. The only possible repeated mark is $x$, proving
the claim.

For $i\ge0$ put
\[
                 W_i=N_F(g^i x)\cap\sigma^i(Y).
\]
Every independent subset of $W_i$ maps injectively to an independent
subset of $W_{i+1}$. Indeed its edges to $g^i x$ are preserved whenever
one image is private, and two marked images in distinct cells are
necessarily a centre and a leaf, hence adjacent. The sets $W_i$ are
periodic, so their independence numbers are equal. In the last step
of a period a maximum independent set therefore maps to a maximum
independent set of $W_0$. It contains every leaf mark, since the
vertices of $U$ are isolated in $F[Y]$. Their preimages in that set,
together with the preceding centre on the orbit of $x$, form exactly
the prescribed star. Their representatives give a violation in the
original system and thus a certificate by Lemma~\ref{rule:S}.
Lemma~\ref{lem:projection} gives the final contradiction.
\end{proof}

\section{Two disjoint missing edges}\label{mis:section}

Throughout this section let
\[
 s\ge1,\qquad H=K_s\vee C_4,\qquad F=K_{s+2}-e,\qquad
 h=s+4,\qquad f=s+2 .
\]
We prove Theorem~\ref{thm:missing}. Its conclusion also holds for
\(\bar H=2K_2\sqcup sK_1\) by complementation.

We will set aside a small set of vertices and divide the others into
\(Q\), a set partitioned into nearly complete graphs, and a remainder \(R\).
Ordinary removal will eliminate all \(K_{s+2}\)'s in \(R\) and all
triangles with two vertices in \(R\) and one in \(Q\). Every edge of
\(H\) belongs to a \(K_{s+2}\), so the vertices in \(R\) of any surviving
copy must be independent. Moreover, the neighbourhood of each vertex
of \(H\) contains an induced \(F\). Thus the remaining task is to make
\(Q\) induced \(H\)-free and to make the neighbourhood in \(Q\) of each
vertex in \(R\) induced \(F\)-free. We first do this on a sample.

\subsection{Repairing a union of cliques}

A clique blow-up of a graph replaces each vertex by a clique, possibly
empty, with all or none of the edges between two such cliques according
to the original adjacency. A template is a graph with numbered vertices.

\begin{lemma}\label{mis:repair}
Let \(0<\xi<1/100\), let \(k\ge1\), and set
\[
 a=\frac{\xi}{100k},\qquad u=\frac{\xi}{10000k^2},\qquad
 t(k)=\left(\frac{u}{100h}\right)^{4h}.
\]
There exist \(K_*,m_0\) bounded by towers of exponentials of fixed
height in \(k+\xi^{-1}\), with height depending only on \(s\), as follows.
In a graph on \(m\ge m_0\) vertices, let \(Q=Q_1\sqcup\cdots\sqcup Q_k\)
and \(R\) be disjoint. They need not cover the graph and parts may be
empty. Suppose each \(Q_i\) is a clique, \(Q\) contains no induced
\(H\), and every induced \(F\) in \(Q\) has at most \(t(k)m\) common
neighbours in \(R\).

At a cost of at most \(\xi m^2\) unordered pairs we can edit inside
\(Q\) and delete edges between \(Q\) and \(R\) so that the following
hold.
\begin{enumerate}
\item Some vertices of \(Q\) are discarded and isolated within
\(Q\cup R\). The rest form a clique blow-up of a template on at most
\(K_*\) vertices, every clique blow-up of which is induced \(H\)-free.
\item For each \(r\in R\) there is an allowed subset of the template
vertices. We keep precisely the original edges from \(r\) to vertices
of \(Q\) in the corresponding cliques. Every clique blow-up of the
template restricted to that subset is induced \(F\)-free.
\end{enumerate}
\end{lemma}

\begin{proof}
All densities, degrees and neighbourhoods in the proof refer to the
original sample, even after vertices have been discarded.

\paragraph{Chains of neighbourhoods.}
For distinct \(i,j\), view vertices \(x\in Q_i\) as rows and put
\(Y_x=N(x)\cap Q_j\). If two of these sets are incomparable under
inclusion, their intersection has size less than \(s\). Otherwise the
two rows, one vertex in each difference and \(s\) common neighbours in
\(Q_j\) induce \(H\). The same assertion holds with the roles of the
parts reversed.

For \(\eta>0\), the sets of size at least \(\eta m\) can be partitioned
into at most \(2/\eta\) chains when \(m\ge 2s/\eta^2\).
Indeed, let an antichain consist of \(\ell\) such sets of total size
\(T\). Apply Cauchy--Schwarz to the multiplicities of the columns to get
\[
                T^2/m\le T+s\ell^2,\qquad \ell\le T/(\eta m),
                \qquad T\le 2m.
\]
Take all distinct minimal sets and assign each row to a minimal set
contained in its neighbourhood. Rows assigned to the same set are
comparable, since their intersection has size at least \(s\).

\paragraph{Choosing a scale.}
Starting with \(\eta=u\), run the following recursion for
\(J=\lceil100k^2/\xi\rceil\) steps. At each step define
\[
 b=u\eta/100,\qquad K=\lceil(20/b)^{2k}\rceil,\qquad
 d=\xi/(100K),\qquad \gamma=d/(100K^2)
\]
and take \(\gamma\) as the next value of \(\eta\). For each ordered
pair of parts each row degree falls in at most one of the intervals
\([\gamma m,\eta m)\). There are at most \(k^2m\) row occurrences over
the ordered pairs. Hence at some step the total number in the interval
is at most \(\xi m/100\). Fix that step and discard all vertices so
counted. Every surviving row towards another part is either high, of
degree at least \(\eta m\), or low, of degree below \(\gamma m\).

For each ordered pair, sort the high rows in each chain by increasing
inclusion and cut the sorted list into consecutive blocks of
\(\lfloor bm\rfloor\) rows, allowing a smaller last block. Each vertex
records its part and, towards each other part, either the low status or
its chain and block. There are at most \(2/b+2/\eta\) blocks for any
one ordered pair, provided \(bm\ge2\). Thus the records give at most
\(k(1+2/b+2/\eta)^{k-1}\le K\) classes. Discard the classes of size
less than \(dm\), losing at most a further \(\xi m/100\) vertices.

\paragraph{A template with arbitrary multiplicities.}
Take a uniform random representative independently in each remaining
class. For a pair of classes in different parts with at least one low
side, the probability of an edge is at most \(\gamma/d\).
With probability at least \(1-K^2\gamma/d>1/2\) all such pairs are
nonedges. Consequently there is a fixed pattern of adjacencies among
the representatives that has this property and occurs with probability
at least \(p_0=2^{-1-K^2}\).

We can find \(h\) distinct representatives per class for which every
transversal has this pattern. Draw \(h\) per class with replacement.
The probability that every transversal works is at least \(p_0^{h^K}\).
Indeed, replicate one coordinate at a time. Conditional on all other
coordinates, the success probability after replication is the
\(h\)-th power of the previous conditional success probability.
Jensen's inequality gives the stated bound by iteration. The chance
of a collision is at most \(Kh^2/(dm)\), which we require to be
strictly smaller.

Use the pattern as our template. Every class is already a clique, and
we put all or none of the edges between classes according to the
template. Each original part remains a clique on its surviving vertices.
An induced \(H\) in any clique blow-up would use at most \(h\) vertices
of each class. The representatives just found would realize it in
the original sample. This also covers a template with fewer than \(h\)
vertices. With no surviving classes we use the empty template.

For each pair of original parts the low rows or columns cost at most
\(2\gamma m^2\) deletions. For a high row chain and a high column
chain the adjacency matrix is nondecreasing in both indices. The number
of block rectangles containing both values is at most the sum of
the two block counts. Indeed, within one row block, the column blocks meeting
the transition from zeros to ones range from the block of the earliest
transition to that of the latest, allowing a transition at an extreme
end. For successive row blocks these ranges are ordered and can share
at most an endpoint block. Each rectangle has at most \(b^2m^2\)
entries. Summing over chain pairs bounds the cost on the high rows and
columns for this pair of parts by
\[
         (8b/\eta+8b^2/\eta^2)m^2\le um^2 .
\]
A constant rectangle requires no change, since every refined class
lies within its recorded block for this comparison. All incidences of
discarded vertices cost at most \(\xi m^2/50\).

\paragraph{Counting one row at a time.}
For \(r\in R\), let \(X_i\) be its original neighbours among the
surviving vertices of \(Q_i\). Drop all \(X_i\) of size below \(am\)
at a cost of at most \(kam\) per vertex \(r\). For each ordered pair of distinct parts
\(i,j\) with both sets nonempty, mark vertices for removal from these
sets. Use the same initial sets for every pair and take the union of
the marks afterwards.

First mark a high row \(x\in X_i\) for removal if
\begin{equation}\label{mis:row}
      |X_j\cap Y_x|\ge u|Y_x|,\qquad |X_j\setminus Y_x|\ge um.
\end{equation}
Fix the row \(x\) and count the vertices \(r\) that cause this mark.
Choose an ordered list of \(s\) distinct vertices of \(X_j\cap Y_x\)
and one vertex of \(X_j\setminus Y_x\). With \(x\) these induce an
\(F\) adjacent throughout to \(r\). Since \(u\eta m\ge2s\) for large
enough \(m\), each such \(r\) contributes at least
\((u|Y_x|/2)^s um\) lists. There are at most \(|Y_x|^s m\)
possible lists, each seen by at most \(t(k)m\) vertices \(r\).
The factor \(|Y_x|^s\) cancels, giving at most
\begin{equation}\label{mis:rowcost}
                 2^s t(k)u^{-s-1}m\le um
\end{equation}
marks for this row. In particular the estimate is independent of
the scale \(\eta\) and the number of refined classes.

Call a remaining high row full if \(|X_j\setminus Y_x|<um\).
The neighbourhoods of the full rows have pairwise intersections of
size at least \((a-2u)m\ge s\), so are nested. Mark their combined
missing vertices in \(X_j\), at most \(um\) in all. Every other
remaining high row satisfies \(|X_j\cap Y_x|<u|Y_x|\). Among their
neighbourhoods the distinct maximal ones form an antichain of total
size at most \(2m\). Mark in \(X_j\) their union there, of size
at most \(2um\). Together with~\eqref{mis:rowcost} this costs at most
\(4um^2\) per ordered pair, summed over \(r\). After implementing all
marks, each surviving high row is complete or anticomplete to the
remaining opposite set. Once more drop all sets of size below \(am\)
at cost at most \(kam\) per \(r\). Write \(X_i'\) for the sets left.

\paragraph{Transferring the signs to whole classes.}
Consider two nonempty sets \(X_i',X_j'\). If on one side more than
\(\gamma m\) high rows are complete to the other side, every opposite
vertex is high and has a neighbour across. Thus every opposite vertex
is complete to the first side. In turn all vertices on the first side
are high and complete across. Call this a positive pair. Otherwise call
it negative, and mark the complete high rows on both sides of this
pair, at most \(\gamma m\) vertices per side. On a negative pair the
remaining edges can only run between low rows and low columns.

If \(ij,j\ell\) are positive and \(i\ell\) negative, exclude from
\(X_i',X_\ell'\) the marks of the negative pair. Each set still has
size at least \((a-\gamma)m\), and each remaining row across that
pair has degree less than \(\gamma m\) or zero. Choose a nonadjacent
pair across them and an ordered \(s\)-tuple of distinct vertices of
\(X_j'\). This gives an induced \(F\) wholly adjacent to \(r\), with at
least \((am/2)^{s+2}\) choices for large \(m\). Counting all ordered
lists of length \(s+2\), with just one violating triple chosen per
bad \(r\), bounds the cost of deleting every edge from all such \(r\)
to \(Q\) by
\[
                  t(k)(2/a)^{s+2}m^2\le um^2.
\]
For every remaining \(r\) the positive pairs therefore form an
equivalence relation upon adding the diagonal.

For each ordered pair of nonempty sets, consider the high row chains
of the first part. In each chain mark for removal the vertices in
the first and last blocks meeting \(X_i'\), after excluding the
complete high rows marked for this particular negative pair, if any.
This costs at most \(4bm/\eta\) per ordered pair and per \(r\).
Again make the marks for each pair independently and take the union.
Vertices used as witnesses in one comparison can be removed by another.

Let \(x,y\) survive in two different parts. If one side is low, the
template has no edge between their classes, as required for this
negative pair. Otherwise both sides are high. In the corresponding
chains there are witnesses \(x_-,x_+\) and \(y_-,y_+\) from the
two sets in blocks strictly before and after the respective blocks
of \(x,y\). They avoid the complete high rows excluded in this
comparison. With \(A\) the original adjacency matrix, the chosen
representatives \(x^*,y^*\) satisfy
\[
             A(x_-,y_-)\le A(x^*,y^*)\le A(x_+,y_+)
\]
by the two inclusion orders. For a positive pair the lower bound is
one. For a negative pair the upper bound is zero. Thus we may allow
all classes met by the surviving neighbours of \(r\). They induce a
disjoint union of cliques, as do all their clique blow-ups. This
excludes \(F\), which is connected and noncomplete even when \(s=1\).
Restoring any original edges from \(r\) to allowed classes can only
reduce the cost.

The total cost divided by \(m^2\) is at most
\[
       \xi/50+k^2(u+2\gamma)+2ka+4k^2u+k^2\gamma+u+4k^2 b/\eta<\xi .
\]
For the size bounds put \(M=k+\xi^{-1}+h\). At each step
\(\ln(1/\gamma)\le M^{O(1)}(1+\ln(1/\eta))\). There are at most
\(M^{O(1)}\) steps, so the largest of \(\eta^{-1},K,d^{-1}\) over
all steps is at most \(\exp(\exp(M^{O(1)}))\). Take \(K_*\) to be
the largest \(K\). It suffices to take \(m_0\) larger than all the
polynomial lower bounds used above and larger than
\(2Kh^2d^{-1}2^{(1+K^2)h^K}\) for every step. This gives the claimed
fixed height.
\end{proof}

\subsection{Sampling a labelling problem}

\begin{lemma}\label{mis:sampling}
Let \(V\) have size \(n\), let \(q\ge2\), and suppose
\(P_{xy}(b,c)=P_{yx}(c,b)\in[0,1]\) for \(x,y\in V\) and
\(b,c\in[q]\), with the diagonal scores zero. For \(U\subseteq V\)
nonempty put
\[
 P(U,g)=\frac1{|U|^2}\sum_{x,y\in U}P_{xy}(g(x),g(y)),\qquad
 M(U)=\max_{g:U\to[q]} P(U,g).
\]
For \(0<\xi<1\), if \(S\) is a uniformly random \(m\)-subset of \(V\),
then \(\mathbb E M(S)\le M(V)+\xi\) whenever \(m\le n\) exceeds a
polynomial in \(\xi^{-1}\) and \(\ln(2q)\).
\end{lemma}

\begin{proof}
Lu, Fan and Zhou~\cite[Lemma~4.1]{LFZ}, with error \(\xi/4\),
give this estimate with that error for some sample size \(l\ge4/\xi\)
bounded by such a polynomial. For \(m\ge l\), restrict an optimal
labelling of \(S\) to a uniform \(l\)-subset \(S'\) of \(S\).
Since diagonal scores vanish, the conditional expected score is
\[
        \frac{m(l-1)}{l(m-1)}M(S)\ge M(S)-1/l .
\]
It is at most \(\mathbb E[M(S')\mid S]\). Now \(S'\) is a uniform
\(l\)-subset of \(V\), giving the conclusion.
\end{proof}

\subsection{Finding the parts in an arbitrary graph}

Write \(\xi=\epsilon/100\) and \(\Delta=N_H(G)/n^h\). We work with
sufficiently small \(\epsilon\). Fox's ordinary removal
theorem~\cite[Theorem~1]{Fox} gives \(0<\beta<\xi\) with
\[
                    \log_2^*(1/\beta)=O_s(\log(1/\epsilon))
\]
such that the following operations are possible for any disjoint
\(R,Q\subseteq V(G)\).
\begin{enumerate}
\item If \(G[R]\) contains fewer than \(\beta n^f\) copies of \(K_f\),
we can eliminate them by deleting at most \(\xi n^2\) edges of \(G[R]\).
\item If fewer than \(\beta n^3\) triangles have two vertices in \(R\)
and one in \(Q\), we can eliminate all such triangles by deleting
at most \(\xi n^2\) edges inside \(R\) or between \(R\) and \(Q\).
\end{enumerate}
For the first assertion pad with isolated vertices up to order \(n\).
For the second, take two copies of \(R\) and one of \(Q\), keeping only
the edges between parts given by the original adjacencies. Pad to
order \(3n\) and apply ordinary triangle removal with parameter
\(\xi/9\). Each original triangle of the specified form gives two
triangles, and deletions project back to the original graph. A fixed
factor in the choice of \(\beta\) accommodates these multiplicities
and any labelling conventions.

Put
\[
        \lambda=\frac{\beta^{s+1}}{100\cdot 2^s s!},
        \qquad \tau_0=\lambda^3/1000,\qquad \alpha_0=1/100.
\]
For a parameter \(0<\alpha<\alpha_0\) to be fixed later, a set is a
near-clique at scale \(w\) if its order is at least \(wn\) and the
number of its missing pairs is at most \(\alpha\) times the square
of its order. The following counting argument is inspired by the
large-clique theorem of Gy\'arf\'as, Hubenko and Solymosi~\cite{GHS}.

\begin{lemma}\label{mis:dense}
Suppose \(R\) contains no near-clique at scale \(\tau_0\).
If \(X\subseteq R\) spans at least \(\lambda n^2\) edges, then
\(G[X]\) contains at least \(c\alpha^2\tau_0^4 n^4\) induced copies of
\(C_4\) for an absolute \(c>0\), provided \(n\ge 100/\tau_0\).
\end{lemma}

\begin{proof}
First suppose some \(U\subseteq X\) has \(|U|\ge2\tau_0n\) and at
most \(\alpha_0|U|^2\) missing pairs. Remove vertices missing more
than \(|U|/10\) other vertices of \(U\). At least \(0.8|U|\) vertices
remain in a set \(U'\). Each nonadjacent pair in \(U'\) has at least
\(0.6|U|-2\ge |U|/2\) common neighbours in \(U'\). Both \(U'\) and
each such common neighbourhood miss at least \(\alpha\) times the
square of their respective orders in pairs. Take as diagonals a
nonedge of \(U'\) and a nonedge in its common neighbourhood. Every
induced four-cycle so obtained is counted twice, giving the bound.

Otherwise at least \(\lambda n\) vertices have degree at least
\(\lambda n\) in \(X\), by the degree sum. Each of their
neighbourhoods in \(X\) misses at least
\(\alpha_0\lambda^2n^2\) pairs. Summing common-neighbour counts over
nonedges of \(X\) therefore gives at least \(\alpha_0\lambda^3 n^3\).
At least \(\alpha_0\lambda^3 n^2/2\) nonedges must each have at least
\(\alpha_0\lambda^3 n/2\ge\tau_0n\) common neighbours in \(X\).
Counting missing diagonals there gives at least
\((\alpha_0\lambda^3 n^2/2)\alpha\tau_0^2 n^2/2\) induced four-cycles,
which suffices.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:missing}]
We first discard one layer of near-cliques.
Let \(L=\lceil1/\xi\rceil\) and define successively
\[
        k_j=\lceil1/\tau_{j-1}\rceil,\qquad
        \tau_j=\min\{\tau_{j-1}/2,t(k_j)/20\}
                   \quad(1\le j\le L),
\]
with \(t\) from Lemma~\ref{mis:repair}. In layer \(j\) repeatedly
extract near-cliques at scale \(\tau_j\) from the remaining graph until
none exists. Some layer \(j\) has union \(B\) of size at most \(\xi n\).
Take \(Q\) to be the union of all previous layers and \(R\) to be
the remainder immediately after this layer. Thus \(Q\) is the disjoint
union of at most \(k=k_j\) near-cliques \(Q_i\), each of size at least
\(\tau_{j-1}n\), and \(R\) has no near-clique at scale \(\tau_j\)
or at scale \(\tau_0\). Pad \(Q\) with empty parts if necessary.

\paragraph{Ordinary copies.}
If \(R\) contains at least \(\beta n^{s+2}\) copies of \(K_{s+2}\),
at least \(\lambda n^s\) of its \(s\)-cliques have a common neighbourhood
in \(R\) spanning at least \(\lambda n^2\) edges. Indeed, counting each
clique as an \(s\)-clique and an edge in this neighbourhood gives at
most \(2\lambda n^{s+2}\) such decompositions if the assertion fails.

If instead at least \(\beta n^3\) triangles have two vertices in \(R\)
and one in \(Q\), some nonempty \(Q_i\) satisfies
\[
  \sum_{xy\in E(G[R])}|N(x)\cap N(y)\cap Q_i|\ge\beta |Q_i|n^2.
\]
At least \(\beta n^2/2\) edges in this sum have at least
\(\beta |Q_i|/2\) common neighbours there. Each such neighbourhood
contains at least \((\beta/2)^s|Q_i|^s/(2s!)\) copies of \(K_s\).
Indeed, the number of ordered lists ruled out by collisions or
missing edges is at most
\(\binom{s}{2}(|Q_i|^{-1}+2\alpha)|Q_i|^s\), small enough for
\(\alpha\le c_s\beta^s\) and \(n\ge C_s/(\tau_L\beta^s)\).
Counting in the opposite order gives at least \(\lambda |Q_i|^s\)
cliques of size \(s\) with at least \(\lambda n^2\) edges in their
common neighbourhood in \(R\).

In either case apply Lemma~\ref{mis:dense} inside those common
neighbourhoods. The \(s\) universal vertices of \(H\) are uniquely
determined, so
\begin{equation}\label{mis:threshold}
                 \Delta\ge c\lambda\tau_L^s\alpha^2\tau_0^4 .
\end{equation}
We will take \(\Delta\) strictly below this bound. We may then fix
both sets of ordinary removal deletions. We postpone making them
until after the sampling argument.

\paragraph{Sampling.}
Call an induced \(F\) in \(Q\) exceptional if it has at least
\(\tau_j n\) common neighbours in \(R\). These neighbours miss at least
\(\alpha\tau_j^2 n^2\) pairs, each completing the \(F\) to an \(H\).
Each \(H\) can arise at most twice, once per nonedge, so the number
of exceptional copies is at most
\[
                      2\Delta n^f/(\alpha\tau_j^2).
\]
Take a uniform sample \(S\) of size \(m\), with \(n\ge 2m\). We check
that the hypotheses of Lemma~\ref{mis:repair} on the sampled parts
hold with probability at least \(1-\xi\).

Fix \(f\) sample positions and condition on their entries forming a
specified nonexceptional \(F\) in \(Q\). In the remaining population
the proportion of common neighbours in \(R\) is at most
\(2\tau_j\le t(k)/10\). The probability of more than \(t(k)m\)
such neighbours in the sample is at most \(\exp(-c't(k)^2m)\) by
the without-replacement Hoeffding bound. Choose \(m\) so
that \(m^f\exp(-c't(k)^2m)<\xi/4\). The probability of sampling a
missing pair inside a \(Q_i\) is at most \(2\alpha m^2\) since
\(\sum_i |Q_i|^2\le n^2\). The probability of sampling an induced
\(H\) or an exceptional \(F\) is at most
\begin{equation}\label{mis:probability}
        2^h h!\Delta m^h+
        \frac{2^{f+1} f!\Delta m^f}{\alpha\tau_L^2}.
\end{equation}
We take \(2\alpha m^2<\xi/4\) and~\eqref{mis:probability} less than
\(\xi/2\), giving the required probability.

\paragraph{One template on the whole graph.}
Use labels consisting of a template on at most \(K_*\) numbered vertices,
a template vertex or a discard symbol for use in \(Q\), and a subset
of the template for use in \(R\). Require all clique blow-ups of the
template to be induced \(H\)-free and all clique blow-ups of its
restriction to the subset to be induced \(F\)-free. Empty templates and
empty subsets are allowed. There are at most \(2^{O((K_*+1)^2)}\)
labels, which we may duplicate to have \(q\ge2\).

On ordered pairs of distinct vertices give score zero for different
templates. For the same template give score one except in the following
cases, when the score is zero.
\begin{enumerate}
\item Within \(Q\) the original adjacency disagrees with the clique
blow-up, counting discarded vertices as isolated.
\item Between \(R\) and \(Q\) there is an original edge and its \(Q\)
endpoint is discarded or lies outside the allowed subset of the \(R\)
endpoint.
\end{enumerate}
The diagonal scores are zero. With the same template, pairs within
\(R\) or meeting \(B\) always score one off the diagonal.

Take \(m\ge m_0\) large enough for Lemma~\ref{mis:sampling} and
\(1/m\le\xi\). On the event just established, Lemma~\ref{mis:repair}
gives \(M(S)\ge1-1/m-2\xi\), counting both orders of each edited
pair. Hence \(\mathbb E M(S)\ge1-4\xi\) and \(M(V(G))\ge1-5\xi\).
If the template proportions in an optimal labelling are \(p_i\), then
\(\max_i p_i\ge\sum_i p_i^2\ge1-5\xi\). Within a largest template
class there are at most \(5\xi n^2/2\) unordered pairs to edit by the
two rules above. Give all remaining vertices this same template with
the discard symbol and empty subset, costing at most \(5\xi n^2\)
further edits. Now \(Q\) is induced \(H\)-free and the neighbourhood
in \(Q\) of every vertex in \(R\) is induced \(F\)-free.

Isolate \(B\) and perform the two sets of reserved deletions, skipping
edges already deleted. Edits within \(Q\) cannot create a triangle
with two vertices in \(R\) and one in \(Q\), and all changes meeting
\(R\) are deletions. Thus no such triangle or \(K_{s+2}\) in \(R\)
remains. Each edge of \(H\) extends to a \(K_{s+2}\), so no edge
within \(R\) can occur in a surviving \(H\). If \(r\in R\) lies
in such a copy, all its neighbours there must be in \(Q\). When \(r\)
is on the four-cycle, its two cycle neighbours and the \(s\) universal
vertices induce \(F\). When \(r\) is universal, the other \(s-1\)
universal vertices and any three cycle vertices induce \(F\).
Both cases are impossible. The total cost is at most
\((5/2+5+1+2)\xi n^2<\epsilon n^2\).

\paragraph{Order of choices and tower height.}
First choose \(\xi,\beta,\lambda,\tau_0,L\) and all \(k_j,\tau_j\).
Since \(\tau_j^{-1}\le(C_s/(\xi\tau_{j-1}))^{C_s}\), we have
\[
             \ln(1/\tau_L)\le C_s^{O(L)}\ln(C_s/(\xi\tau_0)).
\]
As \(L=O(1/\xi)\) and \(\beta<\xi\), this increases the iterated
logarithm of \(1/\beta\) by at most a bounded additive term. Next
take common upper bounds \(K_*,m_0\) over the layers and choose one
\(m\) meeting all the sample size bounds. The exponential tail
condition needs only a fixed power of
\(\xi^{-1}+\max_j t(k_j)^{-1}\). The total increase in tower height
in this step is bounded in terms of \(s\).

Now set \(\alpha=c_s\min\{\beta^s,\xi/m^2\}\) with \(c_s\) sufficiently
small and take \(n_*=\lceil2m+C_s/(\tau_L\beta^s)\rceil\) with \(C_s\)
sufficiently large. Take \(\Delta_*\) half the smaller of the
right-hand side of~\eqref{mis:threshold} and the value of \(\Delta\)
making~\eqref{mis:probability} equal to \(\xi/2\). For \(n\ge n_*\)
and \(\Delta\le\Delta_*\) the preceding repair applies. At smaller
orders a far graph contains at least one copy. Consequently
\[
 \delta_H(\epsilon)\ge\min\{\Delta_*,n_*^{-h}\},\qquad
 L_H(\epsilon)=O_s(\log(1/\epsilon)),
\]
as claimed.
\end{proof}

\section{Concluding remarks}

This paper was generated by GPT-6.3 Astra. The author has
checked the proof overviews  and finds
the overall argument convincing.

\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{ADLRY}
\bibitem[ADLRY]{ADLRY}
N.~Alon, R.~A.~Duke, H.~Lefmann, V.~R\"odl and R.~Yuster,
The algorithmic aspects of the regularity lemma,
\emph{J. Algorithms} \textbf{16} (1994), 80--109.

\bibitem[AFKS]{AFKS}
N.~Alon, E.~Fischer, M.~Krivelevich and M.~Szegedy,
Efficient testing of large graphs,
\emph{Combinatorica} \textbf{20} (2000), 451--476.

\bibitem[BES]{BES}
W.~G.~Brown, P.~Erd\H{o}s and V.~T.~S\'os,
On the existence of triangulated spheres in 3-graphs, and related problems,
\emph{Period. Math. Hungar.} \textbf{3} (1973), 221--228.

\bibitem[CF]{CF}
D.~Conlon and J.~Fox,
\href{https://arxiv.org/abs/1107.4829}{Bounds for graph regularity and removal lemmas},
\emph{Geom. Funct. Anal.} \textbf{22} (2012), 1191--1256.

\bibitem[CF2]{survey}
D.~Conlon and J.~Fox,
Graph removal lemmas, \href{https://arxiv.org/abs/1211.3487}{arXiv:1211.3487}.

\bibitem[EFR]{EFR}
P.~Erd\H{o}s, P.~Frankl and V.~R\"odl,
The asymptotic number of graphs not containing a fixed subgraph and a
problem for hypergraphs having no exponent,
\emph{Graphs Combin.} \textbf{2} (1986), 113--121.

\bibitem[F]{Fox}
J.~Fox,
\href{https://annals.math.princeton.edu/2011/174-1/p17}{A new proof of the graph removal lemma},
\emph{Ann. of Math.} (2) \textbf{174} (2011), 561--579.

\bibitem[Fu]{Furedi}
Z.~F\"uredi, Extremal hypergraphs and combinatorial geometry,
in \emph{Proc. International Congress of Mathematicians}
(Z\"urich, 1994), Birkh\"auser, Basel, 1995, 1343--1352.

\bibitem[GHS]{GHS}
A.~Gy\'arf\'as, A.~Hubenko and J.~Solymosi,
Large cliques in $C_4$-free graphs,
\emph{Combinatorica} \textbf{22} (2002), 269--274.

\bibitem[LFZ]{LFZ}
Y.~Lu, A.~Fan and J.~Zhou,
A polynomial removal lemma for induced four-cycles,
\href{https://arxiv.org/abs/2612.32144}{arXiv:2612.32144} (2026).

\bibitem[O]{OD}
C.~O'Dowd, Fox's bound can be tight for graph removal,
\href{https://hexagonmath.org/2612.12730v1}{Hexagon 2612.12730v1} (2026), preprint.

\bibitem[RS]{RS}
I.~Z.~Ruzsa and E.~Szemer\'edi,
Triple systems with no six points carrying three triangles,
in \emph{Combinatorics} (Keszthely, 1976), Colloq. Math. Soc. J. Bolyai
\textbf{18}, Vol.~II, 939--945.

\bibitem[SS]{SS}
S.~Sapir and A.~Shapira,
\href{https://doi.org/10.1017/S0963548319000233}{The induced removal lemma in sparse graphs},
\emph{Combin. Probab. Comput.} \textbf{29} (2020), 153--162.

\bibitem[S]{Shapira}
A.~Shapira,
\href{https://doi.org/10.4171/ICM2022/36}{Local-vs-global combinatorics},
in \emph{Proceedings of the International Congress of Mathematicians
2022}, EMS Press, 4682--4708.

\bibitem[Sz]{Sz}
E.~Szemer\'edi, Regular partitions of graphs,
in \emph{Probl\`emes combinatoires et th\'eorie des graphes}
(Orsay, 1976), Colloq. Internat. CNRS \textbf{260}, 399--401.

\bibitem[W]{Wang}
X.~Wang, Linear tower height in the induced removal lemma,
\href{https://hexagonmath.org/2612.11287v1}{Hexagon 2612.11287v1} (2026), preprint.

\bibitem[XZ]{XZ}
S.~Xie and T.~Zhu, Two bounds for the graph removal lemma,
\href{https://hexagonmath.org/2701.00326v1}{Hexagon 2701.00326v1} (2027), preprint.
\end{thebibliography}
\end{document}